\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Rigidity of hyperbolic 3-manifolds with convex boundary for dual metrics of curvature bounded below},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\CC}{\mathcal{CC}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Lie}{\mathcal{L}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Mb}{\overline{M}}
\newcommand{\Eb}{\overline{E}}
\newcommand{\Nt}{\widetilde{N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\zz}{\mathfrak{z}}
\newcommand{\II}{\mathrm{I\!I}}
\newcommand{\III}{\mathrm{I\!I\!I}}
\newcommand{\nn}{\mathsf n}
\newcommand{\xx}{\mathsf x}
\newcommand{\m}{\mathbf m}
\newcommand{\sg}{\sigma}
\newcommand{\dS}{\mathrm{d}\mathbb{S}^3}
\newcommand{\pN}{\partial^*\!N}
\newcommand{\ps}{\partial^*\!}
\newcommand{\V}{\mathcal{V}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cT}{\Upsilon}
\newcommand{\Xh}{\widehat X}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\MA}{MA}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Bi}{Bi}
\title[Rigidity for dual metrics of curvature bounded below]{Rigidity of hyperbolic 3-manifolds with convex boundary for dual metrics of curvature bounded below}
\author{Tejasvi Singh Tomar}
\date{}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
The dual metric of a compact hyperbolic 3-manifold with convex boundary measures how the support planes rotate along the boundary. It is defined on the unit normal bundle of the boundary, where it may degenerate; for smooth strictly convex boundary it is the third fundamental form. Schlenker asked in 2003 whether Pogorelov's theorem for non-regular metrics has an analogue here. We prove rigidity if the curvature of the dual metric is bounded below: a homeomorphism between two such manifolds that induces, between the unit normal bundles of their boundaries, a map isotopic to an isometry of the dual metrics is homotopic, and in the orientable case isotopic, to an isometry. The assumption means that the extrinsic curvature measure of the boundary is at least a positive constant times the area. For smooth boundary the rigidity is a theorem of Schlenker, for balls it was announced by Moussong. Vertices and curved edges are allowed, straight edges and flat faces are excluded; the general case remains open. The proof uses an energy identity for deformations and an estimate for the mean curvature.
\end{abstract}
\maketitle
\section{Introduction}

\subsection{The theorem}\label{sec:theorem}
By a \emph{compact hyperbolic $3$-manifold with convex boundary} we mean a compact connected $3$-manifold $N$ with non-empty boundary and with a metric that is locally isometric to a closed convex subset of $\HH^3$ with interior points. If the boundary is smooth and strictly convex, it carries besides its induced metric $\mathrm I$ the third fundamental form
\[
\III(\xi,\zeta)=\mathrm I(B\xi,B\zeta),
\]
where $B$ is the shape operator. We denote by $K_e=\det B>0$ the extrinsic curvature. The curvature of $\III$ is $1-1/K_e$, and its area element is $K_e\,da$. The third fundamental form is also the metric of the dual surface. If $\Nt\subset\HH^3$ is the universal cover of $N$, a boundary point $x$ with exterior unit normal vector $n$ gives the point $n$ of the de Sitter space
\[
\dS=\{n\in\R^{3,1}\mid\langle n,n\rangle=1\},
\]
and $\III$ is the metric that is induced on the surface of all these points.

The last description makes sense without smoothness. Let $\pN$ be the unit normal bundle of the boundary, that is, the set of all pairs $(x,n)$ where $x\in\partial N$ and $n$ is the exterior unit normal vector of a support plane at $x$. Over a point with only one support plane there is one element of $\pN$, over a point of an edge there is an arc, and over a vertex a disc. The set $\pN$ is a closed surface, homeomorphic to $\partial N$. We measure the length of a curve $(x(t),n(t))$ in $\pN$ by $\int|\dot n|\,dt$, that is, only by the rotation of the support plane. If the normal vector determines the point, as is the case for all manifolds in our theorem, this defines a metric $d^*$ on $\pN$, the \emph{dual metric} of $N$. A vertex contributes to it a piece of the unit sphere, and an edge a surface that is ruled by arcs of length equal to the exterior dihedral angles. For smooth strictly convex boundary $\pN=\partial N$, and $d^*$ is the path metric of $\III$. The details are in Section~\ref{sec:dual}.

The \emph{extrinsic curvature measure} $\mu_K$ of $\partial N$ assigns to a set $A\subset\partial N$ the area, in $\dS$, of the set of the exterior unit normals at the points of $A$. It is equal to $K_e\,da$ if $\partial N$ is smooth, and vertices are atoms. For $c>0$ we say that $N$ belongs to the class $\V(c)$ if
\begin{equation}\label{eq:class}
\mu_K\ge c\,da .
\end{equation}
For smooth strictly convex boundary~\eqref{eq:class} means that the curvature of $\III$ is at least $1-1/c$. In Proposition~\ref{prop:curv} we show that in general, for $c\le1$, it means that $d^*$, defined for all $N$ as the infimum of the lengths $\int|\dot n|\,dt$ of the Lipschitz curves $(x(t),n(t))$ in $\pN$, is a metric that induces the topology of the surface $\pN$ and whose curvature, as a measure, is at least $1-1/c$ times its area. In this sense the theorem below is about dual metrics of curvature bounded below. There is no upper bound for $\mu_K$, and we make no assumption on the regularity of the boundary. For example, a finite intersection of balls of $\HH^3$ with interior points, with its vertices and its curved edges, belongs to $\V(1)$.

A homeomorphism $f\colon N^1\to N^2$ induces, uniquely up to isotopy, a homeomorphism $f^*\colon\ps N^1\to\ps N^2$; see Section~\ref{sec:markings}. An isometry $F\colon N^1\to N^2$ maps exterior normals to exterior normals. We say that it \emph{extends} a map $\iota\colon\ps N^1\to\ps N^2$ if $(F(x),dF(n))=\iota(x,n)$ for all $(x,n)\in\ps N^1$.

\begin{theorem}\label{thm:main}
Let $N^1$ and $N^2$ be compact hyperbolic $3$-manifolds with convex boundary, $N^1\in\V(c_1)$ and $N^2\in\V(c_2)$ for some numbers $c_1,c_2>0$. Let $f\colon N^1\to N^2$ be a homeomorphism for which $f^*$ is isotopic to an isometry $\iota\colon\ps N^1\to\ps N^2$ of the dual metrics. Then there is an isometry $F\colon N^1\to N^2$ that extends $\iota$ and is homotopic to $f$. If $N^1$ is orientable or a solid Klein bottle, then $F$ is isotopic to $f$.
\end{theorem}

The boundary may be compressible; balls and solid tori are included. For balls the theorem says that two convex bodies in $\HH^3$ that belong to classes $\V(c)$ and have isometric dual metrics are congruent. This case is covered by a theorem that was announced by Moussong; see Section~\ref{sec:history}. For the other manifolds the theorem is new, apart from smooth boundary and, under other conditions, Fuchsian and quasi-Fuchsian manifolds; see Section~\ref{sec:history}. The proof is new and is the same for all of them.

For smooth boundary the following theorem of Schlenker~\cite[Thm.~0.2]{Sch06} is known. We give a proof in Section~\ref{sec:smooth}, since we use the smooth dependence on the metric; the infinitesimal rigidity follows from the energy identity of this paper. We state the theorem for orientable manifolds, which is the case that we need.

\begin{theorem}\label{thm:smoothintro}
Let $\Mb$ be a compact connected orientable $3$-manifold with non-empty boundary whose interior carries a complete convex co-compact hyperbolic metric. Let $h$ be a smooth metric on $\partial\Mb$ with curvature less than $1$ whose closed geodesics that are contractible in $\Mb$ are longer than $2\pi$. Then $h$ is the third fundamental form of the boundary for a hyperbolic metric on $\Mb$ with smooth strictly convex boundary. This hyperbolic metric is unique up to isometries that are the identity on $\partial\Mb$ and isotopic to the identity, and it can be chosen to depend smoothly on $h$ along smooth paths of such metrics.
\end{theorem}

\subsection{What is excluded}
Condition~\eqref{eq:class} excludes boundaries with straight edges, flat faces or ruled pieces, in particular polyhedra. It also excludes convex cores, since their boundary has no extrinsic curvature outside the bending lamination. For them the dual metric degenerates and is replaced by the bending lamination; Dular and Schlenker~\cite{DS24} proved that it determines the manifold. Convex sets without interior points are not manifolds with boundary in our sense. Section~\ref{sec:examples} contains an example for each case, and the places where the condition is used in the proof. For arbitrary compact hyperbolic manifolds with convex boundary the uniqueness for a given dual metric remains open, apart from the announcement for balls and from the polyhedral and Fuchsian cases that are listed in Section~\ref{sec:history}. We prove no stability estimate.

\subsection{History}\label{sec:history}
\emph{The question.} Schlenker~\cite[Sec.~11, p.~210]{Schlenker03} asks whether the theorem of Pogorelov on isometric immersions of non-regular metrics extends to the metrics on the boundary of hyperbolic manifolds with convex boundary, and adds that the same question arises if the induced metric is replaced by the third fundamental form. In the last section of~\cite{Sch06} it is said that the results for smooth boundary should apply to general convex boundaries. For the induced metric the uniqueness problem is formulated by Prosanov in~\cite[Problem~1.7.3]{Pro20} and in~\cite[Conj.~1.2.4]{Pro23}; in the first text a dual version is mentioned. In~\cite{Prosanov25} Prosanov writes that the results which correspond to those on general boundaries for the dual metrics are still not known. Theorem~\ref{thm:main} answers a part of the question of Schlenker, namely the uniqueness for the manifolds that satisfy~\eqref{eq:class}. The existence of a manifold with a given dual metric is a different problem. It is treated in~\cite{TomQ} for orientable manifolds with boundary components of genus at least two, and in~\cite[Theorems~A and~A$'$]{TomH} for balls, for Fuchsian manifolds and for cusps, and we do not use it.

\emph{Balls.} Hodgson and Rivin~\cite{HR93,HR94} characterized the dual metrics of compact convex polyhedra in $\HH^3$ and proved that each is realized by exactly one polyhedron. For smooth strictly convex bodies the corresponding statement is due to Schlenker~\cite[Th\'eor\`eme~7.3]{Sch96}. Milka~\cite[Thm.~1]{Milka86} states that isometric general closed convex surfaces in de Sitter space which are close to a space-like plane are congruent; for the dual convex bodies the condition is that they are contained in a ball of radius $\operatorname{arsinh}1$. Milka also states the uniqueness for regular surfaces without this restriction, and calls the general case open. For general length metrics on the sphere, and so for all convex bodies, a uniqueness theorem was announced by Moussong; see Davis and Moussong~\cite[Sec.~7.4]{DM99} and the remarks in~\cite[p.~210]{Schlenker03} and in the last section of~\cite{Sch06}. It covers Theorem~\ref{thm:main} for balls. We know of no written proof.

\emph{Other manifolds.} For smooth boundary existence and uniqueness are due to Schlenker~\cite{Sch06}, and in the Fuchsian case to Labourie and Schlenker~\cite{LS00}. For polyhedral boundary the Fuchsian case was treated by Schlenker~\cite{Schlenker01} and by Fillastre~\cite{Fillastre11}, and cusps with a boundary torus by Fillastre and Izmestiev~\cite{FI11}. Fillastre~\cite[Question~2]{Fillastre11} asked for existence and uniqueness for all manifolds with polyhedral boundary. Prosanov~\cite[Thm.~1.10]{Prosanov25} answered this question affirmatively for strictly polyhedral boundary and boundary components of genus at least two. For general dual metrics uniqueness is known for Fuchsian manifolds~\cite{TomF} and for cusps~\cite{TomC}; the proofs use the method of Volkov and Prosanov and not that of the present paper. If the dual metric is smooth with curvature less than $1$, then convex bodies, Fuchsian and quasi-Fuchsian manifolds are determined by it among all convex competitors~\cite[Cor.~4]{TomQ}; this overlaps with Theorem~\ref{thm:main}. Izmestiev~\cite[Sec.~1.10]{Izm11} discusses the infinitesimal rigidity for the third fundamental form of smooth closed surfaces in $\HH^3$.

\emph{The induced metric.} The analogue of Theorem~\ref{thm:main} for the induced metric was conjectured by Prosanov~\cite{Pro23}. It is proved in~\cite{TomZ} for all convex boundaries, in the orientable case as it was conjectured. For convex bodies it is a theorem of Milka~\cite{Mil80}, after Pogorelov~\cite{Pog73}; for the earlier results on other manifolds, due to Labourie~\cite{Lab92}, Schlenker, Prosanov, and Dular and Schlenker~\cite{DS26}, we refer to~\cite{TomZ}. The strategy to obtain uniqueness from an approximation and an estimate that survives the limit goes back to Volkov~\cite{Vol68}. An energy that controls deformations of hyperbolic manifolds with convex boundary by boundary terms was introduced by Dular and Schlenker~\cite{DS26}.

\subsection{Idea of the proof}\label{sec:idea}
Let $N^1$ and $N^2$ be two domains with the same dual metric. We approximate them by smooth strictly convex domains $N^{1,j}$ and $N^{2,j}$ in the same hyperbolic manifolds. The third fundamental forms $h^{1,j}$ and $h^{2,j}$ then converge to the same metric. We join them by a path of smooth metrics that satisfy the conditions of Theorem~\ref{thm:smoothintro}. The theorem gives a path of domains $N_t$ with these third fundamental forms, which begins with $N^{1,j}$ and ends with $N^{2,j}$, and we have to show that $N_t$ moves very little.

This plan is that of~\cite{TomZ}, but the energy used there does not control $\III$, and we need a different one. The Killing fields of $\HH^3$ form the Lie algebra $\so(3,1)\cong\mathfrak{sl}_2(\C)$, which has a complex structure, and a deformation of a hyperbolic manifold is described by a closed $1$-form with values in the flat bundle of the germs of Killing fields. We multiply this form by $\mathrm i$; this operation, which exchanges the roles of the metric and the third fundamental form, goes back to Bonahon~\cite{Bon96} and is used in~\cite[Sec.~6.1]{DS26} and in~\cite[Sec.~4.3]{TomW}. In the interior we represent the result by a pair $(T,T')$ of traceless divergence-free symmetric tensors with $T'=\curl T$ and $T=-\curl T'$. On the boundary the pair and the form differ by the derivative of a section with a translational part $\xi+\varphi\nn$ and a rotational part $\eta+\chi\nn$. With $\dot h=h(s\cdot,\cdot)$ for $h=\III$ we prove in Section~\ref{sec:identity}, for the quantity $\cF=\int\tr(\cdots)$ that is defined in~\eqref{eq:Fdef} by the boundary values of the deformation,
\begin{multline}\label{eq:introid}
\cF=\int_N\bigl(|T|^2+|T'|^2\bigr)dv+\int_{\partial N}\bigl(\langle B\eta,\eta\rangle+H\varphi^2\bigr)da\\
-\int_{\partial N}\bigl(\langle B\xi,\xi\rangle+H\chi^2\bigr)da+2\int_{\partial N}\bigl(\langle\xi,T(\nn)\rangle+\chi\langle T'(\nn),\nn\rangle\bigr)da-2\int_{\partial N}\varphi\,\tau_s\,da ,
\end{multline}
where $H=\tr B$, $\tau_s=\frac12\tr(JBs)$, and $J$ is the rotation by the angle $\pi/2$. The function $\tau_s$ vanishes if $s$ is a multiple of the identity. The field $\xi$ can be prescribed up to one condition, $\curl\xi=\frac12\tr(Bs)+2\chi$, and $\chi$ is constant on each component of the boundary. Every term without a favourable sign therefore contains one of the factors $\xi$, $\chi$ and $\tau_s$, which can be chosen or are given in terms of $s$ and $B$ and vanish for $s=0$. For $s=0$ we may take $\xi=0$ and $\chi=0$, and~\eqref{eq:introid} gives the infinitesimal rigidity. On the other hand the integral of $\cF$ over $t$ is bounded by the variation of $h$, integrated against $H\,da$, without derivatives of $B$ and without any constant that depends on the regularity of the boundary.

To estimate the terms with $\xi$ one has to control $H\,da$ in the dual of the Sobolev space $H^{1/2}$ of the boundary. This is possible with a uniform constant if the boundaries are uniformly of class $C^{1,\delta}$, which is the case if $K_e$ stays between two positive bounds. At vertices and edges it is not. We therefore first multiply the third fundamental forms by a factor $1+\tau$ with $0\le\tau\le\tau_0$. This makes the curvature smaller than $1/(1+\tau)$, and hence $K_e$ is bounded by $2/\tau$. On this part of the path $s$ is a constant multiple of the identity. In this case only the function $H$ itself enters, and we show in Section~\ref{sec:scalar} that the terms with $\xi$ are bounded by $|s|^2$ times
\[
\Lambda=1+\int_{\partial N}H\log^+H\,da ,
\]
and that $\Lambda\le C\tau^{-3/2}$. The second estimate is proved by a covering argument with sections of convex functions, in which all constants depend polynomially on the quotient of the bounds for $K_e$. Because the exponent is smaller than $2$, the domains move by an amount that tends to zero with $\tau_0$, if the factor is increased with a suitable speed. For fixed $\tau_0$ the metrics $(1+\tau_0)h^{1,j}$ and $(1+\tau_0)h^{2,j}$ are then joined by a path along which the motion tends to zero for $j\to\infty$, and finally the factor is reduced to $1$. We let first $j\to\infty$ and then $\tau_0\to0$.

The lower bound for $K_e$ is used in several places: for the strict convexity of the domains and of their limits (Lemma~\ref{lem:class}), for the approximation (Proposition~\ref{prop:approx}), for the convergence of the conformal factors (Lemma~\ref{lem:unif}), for the estimate of $\Lambda$ (Proposition~\ref{prop:LlogL}), and to bound the tangential velocity by the term $\langle B\eta,\eta\rangle$ (Lemma~\ref{lem:speed}).

\subsection{Organization}
Section~\ref{sec:dual} contains the definition of the dual metric and the reduction to marked domains in orientable manifolds. The identity~\eqref{eq:introid} is proved in Section~\ref{sec:identity}, and in Section~\ref{sec:estimates} we derive from it a lower bound for $\cF$ and an upper bound for its integral along a path. Section~\ref{sec:scalar} contains the lower bound for constant multiples of the third fundamental form. In Section~\ref{sec:smooth} we prove a precise form of Theorem~\ref{thm:smoothintro}. The approximation and the path are constructed in Section~\ref{sec:path}, and the proof is completed in Section~\ref{sec:proof}. Section~\ref{sec:examples} contains the examples. In Appendix~\ref{sec:app} we collect facts on the Monge--Amp\`ere equation and on curvature measures. From~\cite{TomZ} we use results on marked domains, on smooth metrics and on uniform constants; they are quoted by number.
\space
\section{The dual metric and marked domains}\label{sec:dual}

\subsection{Conventions}
We regard $\HH^3=\{x\in\R^{3,1}\mid\langle x,x\rangle=-1,\ x\text{ future}\}$ and $\dS$ as subsets of the Minkowski space $\R^{3,1}$. An exterior unit normal vector of a plane in $\HH^3$ is a point of $\dS$. For a domain $N$ with smooth boundary $\nn$ is the exterior unit normal vector, $D$ the Levi-Civita connection of the hyperbolic manifold, $B\xi=D_\xi\nn$ the shape operator, $H=\tr B$, $K_e=\det B$, and $da$ the area element. If $B>0$, the domain is \emph{strictly convex}, and we write
\[
\III=\mathrm I(B\cdot,B\cdot),\qquad C=B^{-1},\qquad H^*=\tr C,\qquad K^*=1-\frac1{K_e},\qquad da^*=K_e\,da .
\]
Here $K^*$ is the curvature and $da^*$ the area element of $\III$, and
\begin{equation}\label{eq:Hda}
H^*da^*=H\,da,\qquad da=(1-K^*)\,da^* .
\end{equation}
By $\nabla$ we denote the Levi-Civita connection of $\partial N$ with the induced metric. An endomorphism of a Euclidean plane has the adjugate $\adj P=\tr(P)\id-P$. By $C$ we also denote constants, when no confusion with $B^{-1}$ is possible; we say each time what they depend on.

By~\cite[Sec.~2.2]{TomZ} the universal cover of a compact hyperbolic manifold $N$ with convex boundary is a closed convex set $\Nt\subset\HH^3$ with interior points, and $N=\Nt/\Gamma$ is a domain in a complete convex co-compact manifold $E=\HH^3/\Gamma$ with $\Gamma\cong\pi_1(N)$. We call $\Gamma$ and $N$ \emph{elementary} if $\Gamma$ is trivial or infinite cyclic. Then $N$ is a ball, a solid torus or a solid Klein bottle. In a projective chart of $\HH^3$ the boundary of $\Nt$ is locally the graph of a convex function $u$ on a domain of $\R^2$, with $\Nt$ above the graph, and the support planes at a point correspond to the elements of the subdifferential $\partial u$. The \emph{Monge--Amp\`ere measure} of $u$ is $\MA(u)(A)=|\partial u(A)|$, the Lebesgue measure of the union of the subdifferentials at the points of $A$.

\subsection{The class \texorpdfstring{$\V(c)$}{V(c)}}\label{sec:class}
For a Borel set $A\subset\partial N$ let $\ps N(A)$ be the set of all pairs $(x,n)\in\pN$ with $x\in A$. If $A$ is contained in a fundamental domain, we regard the vectors $n$ as points of $\dS$, and $\mu_K(A)$ is the area of the set of these points. In a projective chart
\begin{equation}\label{eq:muK}
\mu_K(A)=\int_{\partial u(A)}G(x(p),p)\,dp
\end{equation}
with a smooth positive function $G$, where $x(p)$ is a boundary point for which $p$ is a subgradient. It is unique for almost all $p$. On compact sets $\mu_K$ therefore lies between two positive multiples of $\MA(u)$, and $\mu_K=K_e\,da$ where the boundary is smooth. The class $\V(c)$ was defined in~\eqref{eq:class}. Since $\V(c)\subset\V(c')$ for $c'\le c$, we may always assume that $c\le1$.

\begin{lemma}\label{lem:class}
Let $N\in\V(c)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The boundary of $\Nt$ contains no segment.
\item The map $(x,n)\mapsto n$ is a homeomorphism from $\ps\Nt$ onto a space-like surface of class $C^1$ in $\dS$, whose tangent plane at $n$ is the orthogonal complement of $x$ and $n$.
\item Let $N_n\in\V(c)$ be domains in convex co-compact manifolds $E_n$ that converge to $E$, and suppose that they converge in the Hausdorff sense to a compact convex domain $N$ in $E$ with interior points. Then $N\in\V(c)$. The moduli of strict convexity of $\partial N_n$ and the moduli of continuity of the tangent planes of the surfaces in \textup{(b)} are uniform in $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In a chart $\MA(u)\ge c'$ times the Lebesgue measure with a constant $c'>0$. In dimension two a convex function with this property is strictly convex; see Lemma~\ref{lem:strict}.

(b) By (a) every support plane of $\Nt$ touches $\Nt$ in one point, so that $n$ determines $x$. The function $u$ is strictly convex, and its Legendre transform $u^*$ is therefore of class $C^1$. In the projective model of $\dS$ the set of the points $n$ is locally the graph of $u^*$. If $(x,n)\in\ps\Nt$, the function $\langle x,\cdot\rangle$ is not positive on this set, because $x\in\Nt$, and it is zero at $n$. Hence the tangent plane of the surface at $n$ is orthogonal to $x$, and it is space-like because $x$ is time-like.

(c) Under convergence of convex sets with interior points the measures $\mu_K$ and the areas converge weakly, by Lemma~\ref{lem:measures}(a). Hence $\mu_K\ge c\,da$ for the limit. If one of the moduli were not uniform, we would obtain, after isometries of $\HH^3$ that move given points to a compact set, a sequence of convex functions with $\MA\ge c'$ that converges uniformly to a function which is not strictly convex or whose Legendre transform is not differentiable. This contradicts (a) and (b) for the limit.
\end{proof}

By (b) the surface $\pN$ carries a continuous Riemannian metric, induced from $\dS$. We denote it by $\III$. Its path metric $d^*$ is the \emph{dual metric} of $N$, and the length of a Lipschitz curve $(x(t),n(t))$ in $\pN$ is $\int|\dot n|\,dt$. The \emph{footpoint map}
\[
\pi\colon\pN\to\partial N,\qquad\pi(x,n)=x,
\]
is continuous. Its fibres are points, arcs or closed discs, since they are the spherically convex sets of the normals at a point. The metric $d^*$ is a metric on $\pN$ also where $\pi$ is not injective.

For $\eps>0$ let $N_\eps$ be the set of the points of $E$ at a distance at most $\eps$ from $N$. The map
\[
\pi_\eps\colon\pN\to\partial N_\eps,\qquad\pi_\eps(x,n)=\exp_x(\eps n),
\]
is a homeomorphism, and $\pi=\lim_{\eps\to0}\pi_\eps$ uniformly. In particular $\pN$ is homeomorphic to $\partial N$.

\subsection{Markings}\label{sec:markings}
Let $f\colon N^1\to N^2$ be a homeomorphism. Let $E^k$ be the complete convex co-compact manifold that contains $N^k$, and $\Eb^k$ its compactification by the quotient of the domain of discontinuity, see~\cite[Sec.~2.2]{TomZ}. The complements of the interiors of $N^k$ and of $N^k_\eps$ in $\Eb^k$ are products. Let $\eps$ be small. There is a smooth vector field near $\partial N^k$ whose flow lines intersect $\partial N^k$ and $\partial N^k_\eps$ in exactly one point each, since both are graphs of uniformly Lipschitz functions along a transversal field. By moving the points along the flow lines we obtain homeomorphisms $\bar c^k$ of $\Eb^k$ that are isotopic to the identity and map $N^k$ onto $N^k_\eps$. Let $c^k\colon N^k\to N^k_\eps$ be the restriction of such a homeomorphism, and
\[
f_\eps=c^2\circ f\circ(c^1)^{-1}\colon N^1_\eps\to N^2_\eps .
\]
\emph{The restriction of $f_\eps$ to the boundary is unique up to isotopy. The homeomorphism $f_\eps$ itself is unique up to isotopy if $N^1$ is orientable or elementary, and unique up to homotopy in general.} To see this, let $\bar c$ and $\bar c'$ be two choices of $\bar c^k$. The homeomorphism $\bar c'\circ\bar c^{-1}$ of $\Eb^k$ is isotopic to the identity and maps $N^k_\eps$ to itself. It also maps the complement, a product $\partial N^k_\eps\times[0,1]$, to itself, and on the outer boundary it is isotopic to the identity. By the product structure its restriction to $\partial N^k_\eps$ is homotopic to the identity, and hence isotopic to the identity, since a homeomorphism of a closed surface that is homotopic to the identity is isotopic to it. After an isotopy in a collar of the boundary the restriction of $\bar c'\circ\bar c^{-1}$ to $N^k_\eps$ is the identity on the boundary, and~\cite[Lemma~2.3]{TomZ} gives the remaining assertions. We define
\[
f^*=(\pi_\eps^2)^{-1}\circ f_\eps|_{\partial N^1_\eps}\circ\pi_\eps^1\colon\ps N^1\to\ps N^2 ,
\]
which is well defined up to isotopy, and by the same argument does not depend on $\eps$ up to isotopy. For this definition, and in the proof of Theorem~\ref{thm:main} below, only the uniqueness on the boundary is needed, also if the manifolds are not orientable. For smooth strictly convex boundary $f^*$ is isotopic to $f|_{\partial N^1}$. If an isometry $F$ extends $\iota$ in the sense of Section~\ref{sec:theorem}, then $F(N^1_\eps)=N^2_\eps$ and $F\circ\pi^1_\eps=\pi^2_\eps\circ\iota$.

Let $\Mb$ be a compact connected orientable $3$-manifold with boundary $S\ne\emptyset$ whose interior $M$ carries a convex co-compact hyperbolic metric. We use the space $\CC$ of the marked convex co-compact structures $g$ on $M$, and the metrics $\m_g$ on $M$ that represent them near a given structure, as in~\cite[Sec.~2.2]{TomZ}. The space $\CC$ is a manifold. For $v\in T_g\CC$ let $\dot\m(v)$ be the derivative of $\m_g$ in the direction $v$; its class in $H^1(\pi_1M,\Ad)$ vanishes only for $v=0$. Let $\zz(g)$ be the space of the Killing fields of $(M,\m_g)$. Its dimension is $6$ for the ball, $2$ for the solid torus, and $0$ otherwise.

A \emph{dually marked domain} is a pair $(g,\Xh)$, where $\Xh\colon S\to\pN$ is a homeomorphism onto the normal bundle of a compact convex domain $N\subset(M,\m_g)$ with interior points such that, for small $\eps$, the map $\pi_\eps\circ\Xh\colon S\to\partial N_\eps$ is in the isotopy class that is determined by the marking, that is, $(g,\pi_\eps\circ\Xh)$ is a marked domain in the sense of~\cite[Sec.~2.3]{TomZ}. We write
\[
X=\pi\circ\Xh\colon S\to\partial N .
\]
If the boundary is smooth and strictly convex, $\Xh$ and $X$ determine each other. Two dually marked domains $(g,\Xh)$ and $(g',\Xh')$ are \emph{equivalent} if there is an isometry $a$ of the hyperbolic manifolds with $a\circ\Xh=\Xh'$, where $a$ acts on the normal vectors by its differential. As in~\cite[Sec.~2.3]{TomZ} it follows that $g=g'$. The domain \emph{realizes} a metric $d$ on $S$ if $N\in\V(c)$ for some $c>0$ and $\Xh$ is an isometry from $(S,d)$ to $(\pN,d^*)$.

\begin{theorem}\label{thm:marked}
Let $\Mb$ be orientable, and let $(g_1,\Xh^1)$ and $(g_2,\Xh^2)$ be dually marked domains that realize the same metric $d$ on $S$. Then they are equivalent.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:marked}]
Let first $N^1$ be orientable. We choose the orientation of $N^2$ for which $f$ preserves the orientation. We put $S=\ps N^1$ and $d=d^*(N^1)$. The domain $N^1$ with $\Xh^1=\id$, and the domain $N^2$ with $\Xh^2=\iota$ and with the marking that is transported by $f$, are dually marked domains, because $\iota$ is isotopic to $f^*$, and both realize $d$. By Theorem~\ref{thm:marked} there is an isometry of the hyperbolic manifolds that maps $\ps N^1$ to $\ps N^2$ by $\iota$. Its restriction $F$ to $N^1$ extends $\iota$.

The isometry $F$ extends to $\Eb^1\to\Eb^2$. If $\bar c^1$ is as in the definition of $f_\eps$, then $F\circ\bar c^1\circ F^{-1}$ is isotopic to the identity of $\Eb^2$ and maps $N^2$ onto $N^2_\eps$, so that we may take it for $\bar c^2$. The restrictions of $F$ and of $f_\eps$ to $\partial N^1_\eps$ are isotopic, because $\iota$ is isotopic to $f^*$. After an isotopy of $f_\eps$ in a collar of the boundary the homeomorphism $f_\eps^{-1}\circ F$ of $N^1_\eps$ is the identity on the boundary, and by~\cite[Lemma~2.3]{TomZ} it is isotopic to the identity. Hence $F$ and $f_\eps$ are isotopic as maps from $N^1_\eps$ to $N^2_\eps$. Therefore $F|_{N^1}=(c^2)^{-1}\circ F\circ c^1$ is isotopic to $(c^2)^{-1}\circ f_\eps\circ c^1$, and thus to $f$.

If $N^1$ is not orientable, let $\widehat N^k\to N^k$ be the orientation coverings and $\tau_k$ their covering involutions. The coverings belong to $\V(c_k)$. The maps $f$ and $\iota$ have lifts $\hat f$ and $\hat\iota$ with $\hat f\circ\tau_1=\tau_2\circ\hat f$ and $\hat\iota\circ\tau_1=\tau_2\circ\hat\iota$ for which $\hat f^*$ is isotopic to $\hat\iota$, and by the first part there is an isometry $\widehat F$ that extends $\hat\iota$. The isometries $\widehat F\circ\tau_1$ and $\tau_2\circ\widehat F$ induce the same map on $\ps\widehat N^1$, and so they agree. Therefore $\widehat F$ descends to an isometry $F\colon N^1\to N^2$ that extends $\iota$. With $\bar c^2=F\circ\bar c^1\circ F^{-1}$ the restrictions of $F$ and $f_\eps$ to $\partial N^1_\eps$ are again isotopic. By~\cite[Lemma~2.3]{TomZ}, which holds without orientability, $F$ and $f_\eps$ are homotopic, and isotopic if $\pi_1(N^1)$ is elementary, and as above the same is true for $F|_{N^1}$ and $f$.
\end{proof}

From now on $\Mb$ is orientable.
\space
\section{The energy identity}\label{sec:identity}

In this section $N$ is a compact domain with smooth strictly convex boundary in a convex co-compact hyperbolic manifold $M$, with the metric $\m$. We study infinitesimal deformations of $N$, in which the hyperbolic structure may vary.

\subsection{Germs of Killing fields}\label{sec:killing}
On the oriented hyperbolic manifold we have the cross product $\times$ on the tangent spaces. On $TM\oplus TM$ we consider the connection
\begin{equation}
\cD_X(u,w)=(D_Xu-w\times X,\ D_Xw+u\times X).
\end{equation}
If $u$ is a Killing field and $w=\frac12\curl u$, then $D_Xu=w\times X$ and $\cD(u,w)=0$, and every pair $(u,w)$ at a point is the value of such a parallel section for exactly one germ of a Killing field. So $\cD$ is flat, and $TM\oplus TM$ is the bundle of the germs of Killing fields; $u$ is the translational and $w$ the rotational part. The map
\[
\mathrm i(u,w)=(w,-u)
\]
commutes with $\cD$. This is the complex structure of $\so(3,1)\cong\mathfrak{sl}_2(\C)$, up to the sign.

Let $P$ and $Q$ be $1$-forms with values in $TM$, regarded as endomorphisms when they are defined on all of $TM$. We write
\[
(d^DP)(X,Y)=(D_XP)Y-(D_YP)X,\qquad\langle P\wedge Q\rangle(X,Y)=\langle P(X),Q(Y)\rangle-\langle P(Y),Q(X)\rangle .
\]
The form $(P,Q)$ is closed for $\cD$ if and only if
\begin{equation}\label{eq:closed}
\begin{aligned}
(d^DP)(X,Y)&=-\bigl(Q(X)\times Y-Q(Y)\times X\bigr),\\
(d^DQ)(X,Y)&=P(X)\times Y-P(Y)\times X .
\end{aligned}
\end{equation}
For an endomorphism $Q$ and a positively oriented orthonormal frame with $e_i\times e_j=e_k$ one has
\begin{equation}\label{eq:cross}
Q(e_i)\times e_j-Q(e_j)\times e_i=\tr(Q)e_k-Q^\top(e_k).
\end{equation}
For an endomorphism field $P$ let $\curl P$ be the endomorphism field with $(\curl P)(e_k)=(d^DP)(e_i,e_j)$ for such frames.

\begin{lemma}\label{lem:TT}
Let $(T,T')$ be a closed form with $T$ symmetric, $\tr T=0$ and $\dvg T=0$. Then $T'=\curl T$, $T=-\curl T'$, and $T'$ is symmetric, traceless and divergence-free as well. Moreover
\begin{equation}
d\langle T\wedge T'\rangle=\bigl(|T|^2+|T'|^2\bigr)\,dv .
\end{equation}
\end{lemma}
\begin{proof}
For a symmetric field $T$ the trace of $\curl T$ is zero, and for a symmetric traceless divergence-free $T$ the field $\curl T$ is symmetric. The first equation in~\eqref{eq:closed} and~\eqref{eq:cross} give $\curl T=T'^\top-\tr(T')\id$. The trace shows that $\tr T'=0$, and then $T'=\curl T$ is symmetric. The second equation gives $\curl T'=-T$. The skew-symmetric part of $\curl T'$ is, up to a factor, given by the vector $\dvg T'-\nabla\tr T'$, and since $T$ is symmetric, $\dvg T'=0$. Finally $d\langle T\wedge T'\rangle=\langle d^DT\wedge T'\rangle-\langle T\wedge d^DT'\rangle$, and on the frame $(e_1,e_2,e_3)$ we have $\langle d^DT\wedge T'\rangle=\sum_k|T'(e_k)|^2$ and $\langle T\wedge d^DT'\rangle=-\sum_k|T(e_k)|^2$.
\end{proof}

\subsection{The boundary form}\label{sec:bform}
A deformation of $N$ is the derivative of a smooth path $(\m_t,X_t)$ of hyperbolic metrics on $M$ and embeddings $X_t\colon S\to M$ onto the boundaries of domains $N_t$. We pass to the universal cover of $S$ and to the developing maps. Let $\xx$ be the position of the boundary point in $\HH^3$ and $\nn$ its normal, as functions on the universal cover of $S$ with values in $\R^{3,1}$, and let $\dot\xx$ and $\dot\nn$ be their derivatives. For each point $q$ there are Killing fields $\kappa_q\in\so(3,1)$ with $\kappa_q\xx(q)=\dot\xx(q)$ and $\kappa_q\nn(q)=\dot\nn(q)$, and they are unique up to the rotations about $\nn(q)$. We choose them smoothly in $q$. For tangent vectors $X$ of $S$ put
\begin{equation}\label{eq:aA}
aX=d\dot\xx(X)-\kappa_q\,d\xx(X),\qquad AX=d\dot\nn(X)-\kappa_q\,d\nn(X).
\end{equation}
Differentiating the equations $\langle\xx,\xx\rangle=-1$, $\langle\nn,\nn\rangle=1$ and $\langle\xx,\nn\rangle=0$, and also $\langle d\xx,\nn\rangle=0$ and $\langle d\nn,\xx\rangle=0$, we see that $aX$ and $AX$ are orthogonal to $\xx$ and $\nn$. We regard $a$ and $A$ as endomorphisms of the tangent planes of $\partial N$. They do not change if the same Killing field is added to $\dot\xx$ and $\dot\nn$, so they are defined on $S$. Since $d\nn=d\xx\circ B$, we get $A=aB+\dot B$. We put
\[
e=AC,\qquad\text{so that }A=eB\text{ and }a=e-\dot BC=e+B\dot C .
\]
If $\kappa_q$ is changed by a rotation about $\nn$, then $e$ changes by a multiple of $J$, where
\[
JX=\nn\times X
\]
is the rotation by $\pi/2$ in the tangent planes of $\partial N$. We fix $\kappa_q$ by the condition that $e$ is symmetric. Let
\[
h=\III,\qquad\dot h=h(s\cdot,\cdot).
\]
From~\eqref{eq:aA} we obtain $\dot h(X,Y)=\langle AX,BY\rangle+\langle BX,AY\rangle=2\langle eBX,BY\rangle$. Therefore
\begin{equation}\label{eq:se}
A=\tfrac12Bs,\qquad e=\tfrac12BsC,\qquad\det e=\tfrac14\det s .
\end{equation}
We define
\begin{equation}\label{eq:Fdef}
\cF=\int_{\partial N}\bigl(\tr(Aa)-\tr A\,\tr a\bigr)\,da .
\end{equation}

\begin{lemma}\label{lem:Fdata}
$\displaystyle\cF=\frac12\int_{\partial N}\tr\bigl(s(\dot C-\dot H^*)\bigr)da^*-\frac14\int_{\partial N}H\det(s)\,da$, where $\dot H^*=\tr\dot C$ stands for $\dot H^*\id$.
\end{lemma}
\begin{proof}
For endomorphisms $P,Q$ of a plane $\tr(PQ)-\tr P\tr Q=-\tr(\adj(P)Q)$. With $P=A=eB$ and $a=e+B\dot C$ we have two terms. By the Cayley--Hamilton theorem
\[
\tr(eBe)-\tr(eB)\tr e=\tr\bigl(B(e^2-\tr(e)e)\bigr)=-H\det e .
\]
Since $\adj$ reverses products, $\adj(eB)B=\adj(B)\adj(e)B=K_e\,C\adj(e)B=K_e\adj(CeB)$, and $CeB=\frac12s$. The second term is therefore
\[
-\tr\bigl(\adj(eB)B\dot C\bigr)=-\tfrac12K_e\tr\bigl((\tr(s)\id-s)\dot C\bigr)=\tfrac12K_e\bigl(\tr(s\dot C)-\tr(s)\tr\dot C\bigr).
\]
With $da^*=K_e\,da$ and~\eqref{eq:se} the assertion follows.
\end{proof}

The section $q\mapsto\kappa_q$ is a section of the bundle of germs of Killing fields along the boundary, with translational part $\dot\xx$. In the notation of Section~\ref{sec:killing} it is a pair $(\dot\xx,w)$ with $w\times\nn=\dot\nn$, up to the component along $\xx$. The definition~\eqref{eq:aA} says that the $1$-form $\cD(\dot\xx,w)$ on $\partial N$ has the translational part $a$, and that its rotational part $R$ satisfies $R(X)\times\nn=AX$. Hence $R(X)=JAX+\lambda(X)\nn$ with a $1$-form $\lambda$. We multiply by $\mathrm i$ and get the closed form
\begin{equation}\label{eq:iform}
(\cT,\cT')=(JA+\lambda\,\nn,\ -a)
\end{equation}
on $\partial N$. It is defined on $\partial N$ itself.

\subsection{The representation in the interior}
The deformation of the hyperbolic metric defines a closed form on $N$ with values in $TM\oplus TM$: if $u$ is the vector field on the universal cover that describes the variation of the developing map and $w=\frac12\curl u$, then $\cD(u,w)$ is invariant under $\pi_1(M)$, and its translational part is $\frac12\dot\m$. Its class in the cohomology with values in the flat bundle is that of the variation of the holonomy. On $\partial N$ it is cohomologous to $\cD(\dot\xx,w)$, since $\dot\xx-u$ is the velocity of the boundary in $M$, which is defined on $\partial N$.

\begin{lemma}\label{lem:gauge}
Let $\xi$ be a smooth tangential vector field on $\partial N$ and $\chi$ a function on $\partial N$ that is constant on each component, such that
\begin{equation}\label{eq:curlxi}
\curl\xi=\tr A+2\chi .
\end{equation}
There is exactly one closed form $(T,T')$ on $N$, smooth up to the boundary, with $T$ symmetric, traceless and divergence-free, and exactly one smooth section $(Z,W)$ of $TM\oplus TM$ along $\partial N$ of the form
\[
Z=\xi+\varphi\,\nn,\qquad W=\eta+\chi\,\nn
\]
with a function $\varphi$ and a tangential field $\eta$ on $\partial N$, such that
\begin{equation}\label{eq:split}
(\cT,\cT')=(T,T')+\cD(Z,W)\qquad\text{on }\partial N ,
\end{equation}
and such that $(T,T')$ represents the image under $\mathrm i$ of the class of the deformation.
\end{lemma}
Here $\curl\xi=\langle\nabla_{e_1}\xi,e_2\rangle-\langle\nabla_{e_2}\xi,e_1\rangle$ for frames with $Je_1=e_2$. The fields $\xi,\eta$ and the functions $\varphi,\chi$ are defined on $\partial N$ and not only on its universal cover.
\begin{proof}
The form~\eqref{eq:iform} and the image under $\mathrm i$ of the form of the deformation are cohomologous on $\partial N$. We extend the section by which they differ smoothly to $N$ and obtain a smooth closed form $(\widehat T,\widehat T')$ on $N$ that is equal to $(\cT,\cT')$ on $\partial N$. We look for a section $(Z,W)$ on $N$ such that $T=\widehat T-DZ+W\times\cdot$ has the required properties. For given $Z$ there is exactly one $W$ for which $T$ is symmetric. Then
\[
2T=2\sym\widehat T-\Lie_Z\m ,
\]
and since $(T,T')$ is closed, $2T$ is locally the Lie derivative of $\m$ in the direction of a vector field, and hence a solution of the linearized Einstein equation. Let $\Bi(q)=\dvg q-\frac12d\tr q$. As $\Bi(\Lie_Z\m)=\Delta Z-2Z$, the equation $\Bi(2T)=0$ is
\begin{equation}
-\Delta Z+2Z=-\Bi(2\sym\widehat T)\quad\text{in }N .
\end{equation}
On the boundary we prescribe $Z^\top=\xi$ and $\tr T=0$, that is,
\[
\langle D_\nn Z,\nn\rangle+H\langle Z,\nn\rangle=\tr\widehat T-\dvg_{\partial N}\xi .
\]
This is the boundary value problem in the proof of~\cite[Prop.~3.1]{TomZ}, with other data. It is the Euler--Lagrange equation of a functional with the quadratic part $\int_N(|DZ|^2+2|Z|^2)dv+\int_{\partial N}H\langle Z,\nn\rangle^2da$ on the fields with vanishing tangential part, which is coercive as $H\ge0$. There is exactly one solution, and it is smooth. As in the quoted proof, the trace $\theta$ of $2T$ satisfies $\Delta\theta=4\theta$ and vanishes on the boundary, so that $\theta=0$ and $\dvg T=0$. For the uniqueness let two forms and two sections along $\partial N$ with the required properties be given. The difference of the forms is $\cD\varsigma$ for a section $\varsigma$ on $N$, and by~\eqref{eq:split} on each component of $\partial N$ the sum of $\varsigma$ and of the difference of the sections is parallel. A parallel section over a component $S_l$ is a Killing field that commutes with the holonomy of $\pi_1(S_l)$. It is zero if $\pi_1(N)$ is non-elementary, since the image of $\pi_1(S_l)$ is then non-elementary by~\cite[Lemma~4.4]{TomZ}. Otherwise there is only one component, the parallel section extends to $N$, and we subtract it from $\varsigma$. Then $\varsigma$ is equal to the difference of the sections up to the sign on $\partial N$, and its translational part solves the homogeneous problem and is zero. Since the forms have symmetric translational parts, $\varsigma=0$.

It remains to compute the normal component of $W$ on $\partial N$. Let $(e_1,e_2)$ be a frame with $Je_1=e_2$, so that $e_1\times e_2=\nn$. Since $\langle JAe_1,e_2\rangle-\langle JAe_2,e_1\rangle=\tr A$ and $T$ is symmetric, \eqref{eq:split} gives
\[
\tr A=\langle D_{e_1}Z,e_2\rangle-\langle D_{e_2}Z,e_1\rangle-\langle W\times e_1,e_2\rangle+\langle W\times e_2,e_1\rangle=\curl\xi-2\langle W,\nn\rangle ;
\]
the normal part of $Z$ does not contribute, because $B$ is symmetric. By~\eqref{eq:curlxi} $\langle W,\nn\rangle=\chi$.
\end{proof}

Equation~\eqref{eq:curlxi} can be solved for given $\chi$ if and only if $2\chi\area(S_l)=-\int_{S_l}\tr A\,da$ on each component $S_l$ of $\partial N$. This determines $\chi$.

\subsection{The identity}
\begin{proposition}\label{prop:identity}
With the notation of Lemma~\ref{lem:gauge}
\begin{multline*}
\cF=\int_N\bigl(|T|^2+|T'|^2\bigr)dv+\int_{\partial N}\bigl(\langle B\eta,\eta\rangle+H\varphi^2-\langle B\xi,\xi\rangle-H\chi^2\bigr)da\\
+2\int_{\partial N}\bigl(\langle\xi,T(\nn)\rangle+\chi\langle T'(\nn),\nn\rangle-\varphi\tr(JA)\bigr)da .
\end{multline*}
\end{proposition}
\begin{proof}
We use frames $(e_1,e_2)$ of $T\partial N$ with $Je_1=e_2$ and write $\langle P\wedge Q\rangle$ for $\langle P\wedge Q\rangle(e_1,e_2)$. A direct computation shows that
\[
\langle\cT\wedge\cT'\rangle=\langle JAe_1,-ae_2\rangle+\langle JAe_2,ae_1\rangle=\tr(Aa)-\tr A\tr a .
\]
The normal part of $\cT$ does not contribute, because $\cT'$ is tangential. Hence $\cF=\int\langle\cT\wedge\cT'\rangle da$. We insert~\eqref{eq:split},
\[
\cT=T+DZ-W\times\cdot,\qquad\cT'=T'+DW+Z\times\cdot,
\]
and compute the integrals of the nine products. By Lemma~\ref{lem:TT} the integral of $\langle T\wedge T'\rangle$ is $\int_N(|T|^2+|T'|^2)dv$.

\emph{The products with one factor $T$ or $T'$.} By~\eqref{eq:closed} and~\eqref{eq:cross} we have on $\partial N$
\[
(d^DT)(e_1,e_2)=T'(\nn),\quad(d^DT')(e_1,e_2)=-T(\nn),\quad T(e_1)\times e_2-T(e_2)\times e_1=-T(\nn),
\]
and the last formula holds for $T'$ as well. Integration by parts gives
\[
\int\langle T\wedge DW\rangle da=\int\langle T'(\nn),W\rangle da,\qquad\int\langle DZ\wedge T'\rangle da=\int\langle Z,T(\nn)\rangle da .
\]
Moreover $\langle T\wedge(Z\times\cdot)\rangle=\langle Z,e_2\times T(e_1)-e_1\times T(e_2)\rangle=\langle Z,T(\nn)\rangle$, and in the same way $-\langle(W\times\cdot)\wedge T'\rangle=\langle W,T'(\nn)\rangle$. The four products together contribute
\[
2\int\bigl(\langle Z,T(\nn)\rangle+\langle W,T'(\nn)\rangle\bigr)da .
\]

\emph{The products without $T$ and $T'$.} The curvature of $\HH^3$ is $R(X,Y)W=-W\times(X\times Y)$, so
\[
\int\langle DZ\wedge DW\rangle da=-\int\langle Z,R(e_1,e_2)W\rangle da=\int\langle Z,W\times\nn\rangle da=-\int\langle\xi,J\eta\rangle da .
\]
From $\langle W\times X,Z\times Y\rangle=\langle W,Z\rangle\langle X,Y\rangle-\langle W,Y\rangle\langle X,Z\rangle$ we get
\[
-\langle(W\times\cdot)\wedge(Z\times\cdot)\rangle=\langle W,e_2\rangle\langle Z,e_1\rangle-\langle W,e_1\rangle\langle Z,e_2\rangle=-\langle\xi,J\eta\rangle .
\]
For the two remaining products we use, for tangential $X$,
\[
D_XZ=\nabla_X\xi+\varphi BX+\bigl(d\varphi(X)-\langle B\xi,X\rangle\bigr)\nn
\]
and $Z\times e_1=\varphi e_2-\langle\xi,e_2\rangle\nn$, $Z\times e_2=-\varphi e_1+\langle\xi,e_1\rangle\nn$. It follows that
\[
\langle DZ\wedge(Z\times\cdot)\rangle=\langle\xi,\nabla\varphi\rangle-\langle B\xi,\xi\rangle-\varphi\dvg\xi-H\varphi^2 ,
\]
whose integral is $\int(-2\varphi\dvg\xi-\langle B\xi,\xi\rangle-H\varphi^2)\,da$. The product $-\langle(W\times\cdot)\wedge DW\rangle$ is the same expression in $W$, and since $\chi$ is constant on each component, the integral is $\int(-\langle B\eta,\eta\rangle-H\chi^2)\,da$; the terms $\langle\eta,\nabla\chi\rangle-\chi\dvg\eta$ have the integral zero. Altogether
\begin{multline*}
\cF=\int_N\bigl(|T|^2+|T'|^2\bigr)dv+2\int\bigl(\langle\xi,T(\nn)\rangle+\varphi\langle T(\nn),\nn\rangle+\langle\eta,T'(\nn)\rangle+\chi\langle T'(\nn),\nn\rangle\bigr)da\\
-\int\bigl(2\langle\xi,J\eta\rangle+2\varphi\dvg\xi+\langle B\xi,\xi\rangle+H\varphi^2+\langle B\eta,\eta\rangle+H\chi^2\bigr)da .
\end{multline*}

\emph{Two relations on the boundary.} The tangential part of $\cT$ is $JA$. The trace of the tangential part of~\eqref{eq:split} is $\tr(JA)=-\langle T(\nn),\nn\rangle+\dvg\xi+H\varphi$, because $\tr T=0$, that is,
\begin{equation}\label{eq:rel1}
\dvg\xi=\langle T(\nn),\nn\rangle-H\varphi+\tr(JA) .
\end{equation}
The form $\cT'$ has no normal part. For tangential $X$ therefore
\[
0=\langle T'(X),\nn\rangle+d\chi(X)-\langle B\eta,X\rangle+\langle Z\times X,\nn\rangle,\qquad\langle Z\times X,\nn\rangle=\langle J\xi,X\rangle ,
\]
and the tangential part of $T'(\nn)$ is
\begin{equation}\label{eq:rel2}
T'(\nn)^\top=B\eta-J\xi .
\end{equation}
By~\eqref{eq:rel1} $2\varphi\langle T(\nn),\nn\rangle-2\varphi\dvg\xi=2H\varphi^2-2\varphi\tr(JA)$, and by~\eqref{eq:rel2} $2\langle\eta,T'(\nn)\rangle=2\langle B\eta,\eta\rangle-2\langle\eta,J\xi\rangle=2\langle B\eta,\eta\rangle+2\langle\xi,J\eta\rangle$. We insert this in the last formula for $\cF$. The terms with $\langle\xi,J\eta\rangle$ cancel, and the proposition follows.
\end{proof}

With $A=\frac12Bs$ the condition~\eqref{eq:curlxi} is $\curl\xi=\frac12\tr(Bs)+2\chi$, and the proposition is the formula~\eqref{eq:introid}, in which neither the curvature $K_e$ nor derivatives of $s$ occur.

\begin{corollary}\label{cor:rigid}
If $\dot h=0$ for a deformation of $N$, then the deformation is trivial: the variation of the hyperbolic structure is zero, and the velocity of the boundary is the restriction of a Killing field in $\zz(g)$. In particular $\dot C=0$.
\end{corollary}
\begin{proof}
In this case $s=0$, so $A=0$ and $\cF=0$. We take $\xi=0$ and $\chi=0$. All terms on the right side of the formula in Proposition~\ref{prop:identity} are non-negative, and since $B>0$, we get $T=T'=0$, $\eta=0$ and $\varphi=0$. By~\eqref{eq:split} the form~\eqref{eq:iform} vanishes, and hence $a=0$ and $\lambda=0$, and $\kappa_q$ is locally constant in $q$. The class of the deformation is zero, so that the variation $v$ of the structure vanishes. After subtracting the variation of the developing map, which is then a Killing field, the velocity of the boundary is on each component $S_l$ of $\partial N$ given by an element of $\so(3,1)$ that commutes with the holonomy of $\pi_1(S_l)$. If $\pi_1(N)$ is non-elementary, the image of $\pi_1(S_l)$ is non-elementary by~\cite[Lemma~4.4]{TomZ}, and this element is zero. If $\pi_1(N)$ is elementary, there is only one component, on which $\pi_1(S)\to\pi_1(N)$ is onto, and the element belongs to $\zz(g)$.
\end{proof}

For a ball in $\HH^3$ and $s$ a multiple of the identity the proposition can be verified directly. Let $N$ be a ball whose radius $r$ increases with velocity one. Then $a=c\id$ and $A=\id$ with $c=\coth r$, since $\dot\xx$ and $\dot\nn$ have the values $\nn$ and $\xx$ and $\kappa_q$ is a boost; hence $\cF=-2c\area(\partial N)$. On the other side $T=T'=0$, $\xi=0$ and $\varphi=0$, $\eta=0$, $\chi=-1$, and the right side is $-\int H\,da=-2c\area(\partial N)$.
\space
\section{Two estimates for \texorpdfstring{$\cF$}{F}}\label{sec:estimates}

For a deformation of a smooth strictly convex domain $N$, with $(T,T')$, $\varphi$ and $\eta$ as in Lemma~\ref{lem:gauge}, let
\begin{equation}\label{eq:energy}
\cE=\int_N\bigl(|T|^2+|T'|^2\bigr)dv+\int_{\partial N}\bigl(\langle B\eta,\eta\rangle+H\varphi^2\bigr)da .
\end{equation}
It depends on the choice of $\xi$. For an endomorphism $P$ of a tangent plane of $\partial N$ we denote by $|P|$ the Hilbert--Schmidt norm with respect to $h=\III$. For the self-adjoint endomorphism $s$ we have $|s|^2=\tr(s^2)$, and the eigenvalues of $e=\frac12BsC$ are those of $\frac12s$. Since $A=eB$ with $e$ symmetric and $B\ge0$,
\begin{equation}\label{eq:trA}
|\tr A|\le\tfrac12|s|H,\qquad|\tr(JA)|\le\tfrac12|s|H .
\end{equation}

\subsection{Sobolev spaces on the boundary}\label{sec:sobolev}
We compare the boundaries of all domains close to a given one with a fixed smooth surface. Let $S_0$ be a closed smooth surface in $M$ and $V$ a smooth vector field near $S_0$ that is transversal to $S_0$. We consider domains $N$ whose boundary is a graph over $S_0$ along the flow lines of $V$, given by a function $\rho$ on $S_0$. We say that $\partial N$ is \emph{uniformly Lipschitz} if $\rho$ satisfies a fixed Lipschitz condition, $\langle V,\nn\rangle$ is bounded from below by a fixed positive constant, and $\partial N$ is contained in a fixed compact set. Functions on $\partial N$ are regarded as functions on $S_0$. For $0<r\le1$ let $B_r$ denote the balls of radius $r$ in $S_0$. The space $H^{1/2}$ and its norm
\[
\|f\|_{1/2}^2=\int_{S_0}|f|^2+\iint_{S_0\times S_0}\frac{|f(x)-f(z)|^2}{|x-z|^3}\,dx\,dz
\]
are defined on $S_0$, where $|x-z|$ is the distance. For $1$-forms we use their coefficients in fixed charts, and for vector fields along $\partial N$ their coefficients in fixed frames of $TM$. Let $\|\cdot\|_{-1/2}$ be the dual norm. The tangent vectors of $\partial N$ that correspond to coordinate vectors on $S_0$, the coefficients of the induced metric, its area density, and the components of $\nn$ are smooth functions of $(x,\rho(x),\nn(x))$, and the derivative of $\nn$ is bounded by $C(1+H)$.

A function or vector field in $H^{1/2}$ along $\partial N$ has an extension to $N$ in $H^1$ whose norm is bounded by a constant times that in $H^{1/2}$, with a constant that depends only on the Lipschitz bounds~\cite[Ch.~3]{McL00}. If $T$ is a symmetric divergence-free tensor on $N$ that is smooth up to the boundary and $\Xi$ is an extension of a field $\zeta$ along $\partial N$, then $\int_{\partial N}\langle\zeta,T(\nn)\rangle da=\int_N\langle D\Xi,T\rangle dv$, and therefore
\begin{equation}\label{eq:pair}
\Bigl|\int_{\partial N}\langle\zeta,T(\nn)\rangle\,da\Bigr|\le C\|T\|_{L^2(N)}\|\zeta\|_{1/2} .
\end{equation}

Let $m=H\,da$, regarded as a measure on $S_0$. For uniformly Lipschitz $\partial N$
\begin{equation}\label{eq:growth}
m(B_r)\le Cr\qquad(0<r\le1) .
\end{equation}
To see this let $\zeta\ge0$ be a function that is one on $B_r$, with support in $B_{2r}$ and $|\nabla\zeta|\le C/r$. For a vector field $Y$ in $M$ the divergence on $\partial N$ of its tangential part is $\dvg_{\partial N}Y-H\langle Y,\nn\rangle$, where $\dvg_{\partial N}Y=\sum\langle D_{e_i}Y,e_i\rangle$. With $Y=\zeta V$ we obtain
\[
c\,m(B_r)\le\int\zeta H\langle V,\nn\rangle da=\int\dvg_{\partial N}(\zeta V)\,da\le\frac Cr\,r^2 .
\]
In particular $\int H\,da\le C$.

\subsection{The lower bound for \texorpdfstring{$C^{1,\delta}$}{C(1,delta)} boundaries}
\begin{proposition}\label{prop:lower}
Let $\partial N$ be uniformly Lipschitz and suppose that $\nn$ satisfies a H\"older condition $|\nn(x)-\nn(z)|\le C_\delta|x-z|^\delta$ on $S_0$ with $\delta\in(0,1)$. For every deformation there is a field $\xi$ as in Lemma~\ref{lem:gauge} for which
\[
\cE\le2\cF+C\int_{\partial N}H|s|^2da,\qquad|\chi|\le C\Bigl(\int_{\partial N}H|s|^2da\Bigr)^{1/2} .
\]
The constant $C$ depends only on $\delta$, $C_\delta$, on the constants in the definition of uniformly Lipschitz boundaries, and on $S_0$, $V$ and the metric near $S_0$.
\end{proposition}
\begin{proof}
Let $q=\bigl(\int H|s|^2da\bigr)^{1/2}$. All constants in this proof are of the kind described in the proposition.

\emph{Step 1. The trace inequality.} We claim that $m(B_r)\le Cr^{1+\delta}$ for small $r$. In the proof of~\eqref{eq:growth} let $Y=\zeta Y_0$, where $Y_0$ is a parallel or another smooth extension of the vector $\nn(x_0)$ at the centre of $B_r$. On $B_{2r}$ we have $\langle Y_0,\nn\rangle\ge\frac12$ for small $r$, and
\[
\dvg_{\partial N}(\zeta Y_0)=\langle\nabla\zeta,Y_0^\top\rangle+O(1),\qquad|Y_0^\top|\le Cr^\delta,
\]
so that $\int\dvg_{\partial N}(\zeta Y_0)da\le C(r^{-1}r^\delta r^2+r^2)$. By the trace theorem of Adams, Lemma~\ref{lem:adams},
\begin{equation}\label{eq:trace}
\int f^2\,dm\le C\|f\|_{1/2}^2 .
\end{equation}

\emph{Step 2. The choice of $\xi$ and $\chi$.} The constants $\chi$ are determined by $2\chi\area(S_l)=-\int_{S_l}\tr A\,da$, and by~\eqref{eq:trA} and the inequality of Cauchy and Schwarz $|\chi|\le Cq$; the areas are bounded from below because the boundaries are graphs over $S_0$. Equation~\eqref{eq:curlxi} is the equation $d\xi^\flat=(\tr A+2\chi)\,da$ for the $1$-form $\xi^\flat$ that is dual to $\xi$ on $\partial N$. As an equation for $2$-forms on $S_0$ it does not contain the metric of $\partial N$. For functions $f$ by~\eqref{eq:trA} and~\eqref{eq:trace}
\[
\Bigl|\int f\tr A\,da\Bigr|\le q\Bigl(\int f^2dm\Bigr)^{1/2}\le Cq\|f\|_{1/2} .
\]
The $2$-form on the right side has therefore a norm in $H^{-1/2}$ of at most $Cq$, and its integral over each component is zero. We solve the equation by $\xi^\flat=*\,dw$ with the star operator of $S_0$, where $w$ is the solution of a Poisson equation on $S_0$. Then $\xi^\flat$ is smooth and $\|\xi^\flat\|_{1/2}\le Cq$.

\emph{Step 3. Multipliers.} Let $g$ be a smooth function of $(x,\rho,\nn)$. We claim that $\|gf\|_{1/2}\le C\|f\|_{1/2}$, where $C$ depends on $g$. Since $|g(x)-g(z)|\le C(|x-z|+|\nn(x)-\nn(z)|)$, it is sufficient to show that
\[
\int G f^2\,dx\le C\|f\|_{1/2}^2,\qquad G(x)=\int_{S_0}\frac{|\nn(x)-\nn(z)|^2}{|x-z|^3}\,dz .
\]
By Lemma~\ref{lem:adams} this follows if the integral of $G$ over $B_r$ is at most $Cr^{1+\delta'}$ for some $\delta'>0$. We write $z=x+y$ in charts. For $|y|\le r$ we have
\[
\int_{B_r}|\nn(x+y)-\nn(x)|^2dx\le C|y|^\delta\int_{B_r}|\nn(x+y)-\nn(x)|\,dx\le C|y|^{1+\delta}\bigl(m(B_{2r})+r^2\bigr),
\]
because $|\partial\nn|\le C(1+H)$. The part of the integral with $|y|\le r$ is at most $C(m(B_{2r})+r^2)\int_0^rt^{\delta-1}dt\le Cr^{1+2\delta}$. The part with $|y|>r$ is at most $Cr^2\int_r^1t^{2\delta-2}dt+Cr^2$, which is bounded by $Cr^{1+\delta}$. This proves the claim. In particular the components of $\xi$, which are obtained from the coefficients of $\xi^\flat$ by multiplication with such functions, satisfy $\|\xi\|_{1/2}\le Cq$, and the same argument with $f=1$ shows that $\|\nn\|_{1/2}\le C$.

\emph{Step 4. Conclusion.} By~\eqref{eq:pair} and the previous steps
\[
\Bigl|\int\langle\xi,T(\nn)\rangle da\Bigr|\le Cq\|T\|_{L^2},\qquad\Bigl|\int\chi\langle T'(\nn),\nn\rangle da\Bigr|\le Cq\|T'\|_{L^2} .
\]
Since $\langle B\xi,\xi\rangle\le H|\xi|^2$, by~\eqref{eq:trace} $\int(\langle B\xi,\xi\rangle+H\chi^2)da\le Cq^2$. Finally by~\eqref{eq:trA}
\[
2|\varphi\tr(JA)|\le H|\varphi||s|\le\tfrac12H\varphi^2+\tfrac12H|s|^2 .
\]
We insert these inequalities in Proposition~\ref{prop:identity} and obtain $\cF\ge\frac12\cE-Cq^2$.
\end{proof}

\subsection{The upper bound along a path}
\begin{proposition}\label{prop:upper}
Let $N_t$, $t\in[a,b]$, be the domains of a smooth path of deformations, with $h_t=\III$, $\dot h=h(s\cdot,\cdot)$ and $\dot s=\frac{\partial}{\partial t}s$ on $S$. Then
\[
\int_a^b\cF\,dt\le\max_{t=a,b}\int_SH|s|\,da+\frac12\int_a^b\!\!\int_SH|\dot s|\,da\,dt+\int_a^b\!\!\int_SH|s|^2da\,dt .
\]
\end{proposition}
\begin{proof}
Let $I(t)=\int_S\tr(s(C-H^*))\,da^*$. The derivative of $da^*$ is $\frac12\tr(s)\,da^*$, so by Lemma~\ref{lem:Fdata}
\[
\dot I=\int_S\Bigl(\tr\bigl(\dot s(C-H^*)\bigr)+\tfrac12\tr(s)\tr\bigl(s(C-H^*)\bigr)\Bigr)da^*+2\cF+\frac12\int_SH\det(s)\,da .
\]
For every endomorphism $P$ we have $\tr(P(C-H^*))=-\tr(P\adj C)$, and since $\adj C$ is positive and self-adjoint for $h$,
\[
\bigl|\tr\bigl(P(C-H^*)\bigr)\bigr|\,da^*\le|P|\tr(\adj C)\,da^*=|P|H^*da^*=|P|H\,da .
\]
With $|\tr s|\le\sqrt2|s|$ and $|\det s|\le\frac12|s|^2$ we obtain
\[
2\cF\le\dot I+\int_SH|\dot s|\,da+\Bigl(\frac1{\sqrt2}+\frac14\Bigr)\int_SH|s|^2da .
\]
We integrate, and use $|I|\le\int H|s|\,da$ at the ends.
\end{proof}

The estimate involves no constant that depends on the regularity of $\partial N_t$. Its first two terms, which are linear in $s$, cannot be omitted: if $h_t$ oscillates in time with a small amplitude and has in addition a high frequency on $S$, the last term may be small and $\int\cF\,dt$ large.
\space
\section{Constant multiples of the third fundamental form}\label{sec:scalar}

In this section we estimate $\cE$ for deformations with
\begin{equation}\label{eq:scalar}
s=\beta\id,\qquad\beta\in\R\text{ constant on }\partial N,
\end{equation}
without assuming a H\"older condition for $\nn$. Let $N_0$ be a fixed compact domain with interior points in a hyperbolic manifold and $0<c\le1$. We consider smooth strictly convex domains $N$ in hyperbolic manifolds with $K_e\ge c$ that are close to $N_0$: the marked hyperbolic structures are close, and $N$ is close to $N_0$ in the Hausdorff sense. In this section $C_0$ denotes constants, which may change from line to line, that depend only on $c$ and on such a neighbourhood of $N_0$, but not on an upper bound for $K_e$. All boundaries are uniformly Lipschitz with respect to a fixed surface $S_0$ and a field $V$ as in Section~\ref{sec:sobolev}, because the convex sets contain a fixed ball and are contained in a fixed compact set.

\begin{proposition}\label{prop:scalar}
Let $\Lambda=1+\int_{\partial N}H\log^+H\,da$. If~\eqref{eq:scalar} holds, there is a field $\xi$ as in Lemma~\ref{lem:gauge} for which
\[
\cE\le2\cF+C_0\beta^2\Lambda,\qquad|\chi|\le C_0|\beta| .
\]
\end{proposition}
\begin{proposition}\label{prop:LlogL}
If $c\le K_e\le c_+$ on $\partial N$, then $\Lambda\le C_0\,(c_+/c)^{3/2}$.
\end{proposition}

\subsection{Reduction to the measure \texorpdfstring{$H\,da$}{H da}}
Assume~\eqref{eq:scalar}. Then $A=\frac\beta2B$, and hence
\begin{equation}\label{eq:scalarA}
\tr A=\tfrac\beta2H,\qquad\tr(JA)=0,\qquad|\chi|\le C_0|\beta| .
\end{equation}
As in the proof of Proposition~\ref{prop:lower} we solve~\eqref{eq:curlxi} on $S_0$. Let $w$ be the solution on $S_0$ with mean value zero on each component of $\Delta_0w=\varrho$, where $\varrho\,da_0=(\frac\beta2H+2\chi)\,da$, and let $\xi_0=*\,dw$; here $\Delta_0$, $*$ and $da_0$ are the operators and the area element of $S_0$. We define $\xi$ by $\xi^\flat=\xi_0$ on $\partial N$. Then $|\xi|\le C_0|\xi_0|$, since the boundary is uniformly Lipschitz. By~\eqref{eq:growth} the measure $m=H\,da$, regarded as a measure on $S_0$, satisfies $m(B_r)\le C_0r$.

\begin{lemma}\label{lem:potential}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle\iint_{S_0\times S_0}\frac{dm(x)\,dm(z)}{|x-z|}\le C_0\Lambda$ \quad and\quad $\|\xi_0\|_{1/2}^2\le C_0\beta^2\Lambda$.
\item $\|\nn\|_{1/2}^2\le C_0\Lambda$.
\item $\displaystyle\int_{\partial N}(1+H)|\xi_0|^2da\le C_0\beta^2\Lambda$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By symmetry it is sufficient to integrate over the pairs with $H(z)\le H(x)$. Let $x$ be fixed and $r_x=\min(1,1/H(x))$. Since the density of $m$ at $z$ is at most $C_0H(x)$, the integral over $|x-z|<r_x$ is at most $C_0H(x)r_x\le C_0$. The integral over $|x-z|\ge r_x$ is by~\eqref{eq:growth} at most $C_0(1+\int_{r_x}^1m(B_t(x))t^{-2}dt)\le C_0(1+\log^+H(x))$. We integrate over $x$ with respect to $m$. The kernel of $(1-\Delta_0)^{-1/2}$ on $S_0$ is bounded by a constant times $1/|x-z|$, so the double integral bounds $\|m\|_{-1/2}^2$. The operator $\varrho\mapsto*\,dw$ is bounded from $H^{-1/2}$ to $H^{1/2}$ on functions with vanishing integrals, and the area measure of $\partial N$ has a bounded density.

(b) In charts let $\Delta_y\nn(x)=\nn(x+y)-\nn(x)$ with $0<|y|\le1$. It is bounded by $C_0\int_0^{|y|}(1+H)$, where the integral is taken along the segment from $x$ to $x+y$. Let $a_y(x)$ be the part of this bound that comes from the set where $H<1/|y|$, and $b_y(x)$ the rest. As $|\Delta_y\nn|$ is bounded, $|\Delta_y\nn|^2\le C_0(a_y^2+b_y)$. By the inequality of Cauchy and Schwarz and Fubini's theorem
\[
\int a_y^2\,dx\le C_0|y|^2\int_{\{H<1/|y|\}}(1+H)^2,\qquad\int b_y\,dx\le C_0|y|\int_{\{H\ge1/|y|\}}(1+H) .
\]
We multiply by $|y|^{-3}$ and integrate over $|y|\le1$. In polar coordinates the integral of the first term is at most
\[
C_0\int(1+H)^2\Bigl(\int_0^{\min(1,1/H)}dt\Bigr)dx\le C_0\int(1+H)\,dx,
\]
and that of the second term is at most $C_0\int(1+H)\bigl(\int_{1/H}^1t^{-1}dt\bigr)^+dx\le C_0\Lambda$.

(c) The integral of $|\xi_0|^2$ without the factor $H$ is bounded by (a). It remains to estimate $\int|\xi_0|^2dm$. We use conformal charts of $S_0$. The gradient of the Green function of $S_0$ is there equal to $\frac1{2\pi}(x-z)/|x-z|^2$ up to a term that is bounded by $C_0(1+|\log|x-z||)$. By~\eqref{eq:growth} the integral of the last function with respect to $m$ is bounded. The contributions of the constant $\chi$ and of points $z$ outside a chart are at most $C_0|\beta|$. So it suffices to show that for a disc $U$ in such a chart and $x\in U$
\begin{equation}\label{eq:riesz}
\int_U|\mathcal C(x)|^2\,dm(x)\le C_0\Lambda,\qquad\mathcal C(x)=\int_U\frac{dm(z)}{z-x},
\end{equation}
where we regard $U$ as a subset of $\C$. The following argument is due to Melnikov and Verdera~\cite{MV95}. We write $m$ for the restriction of $m$ to $U$. For $\eps>0$ let $\mathcal C_\eps(x)$ be the integral over $|z-x|>\eps$. Then
\[
\int|\mathcal C_\eps|^2dm=\iiint_{|x-y|>\eps,\,|x-z|>\eps}\frac{dm(x)\,dm(y)\,dm(z)}{(y-x)\overline{(z-x)}} .
\]
The part of the integral with $|y-z|\le\eps$ is at most $C_0$: there $|x-z|\ge\frac12|x-y|$, and the integral of $|x-y|^{-2}m(B_\eps(y))$ over $|x-y|>\eps$ is at most $C_0\eps\int\!\int_{|x-y|>\eps}|x-y|^{-2}dm\,dm\le C_0$. The domain that remains is symmetric in $x,y,z$. For a triangle with the vertices $x,y,z$, with the sides $a_1,a_2,a_3$, the opposite angles $\alpha_1,\alpha_2,\alpha_3$ and the circumradius $R_\triangle$, the sum of $((y-x)\overline{(z-x)})^{-1}$ over all six permutations of the vertices is
\[
\frac{2\cos\alpha_1}{a_2a_3}+\frac{2\cos\alpha_2}{a_3a_1}+\frac{2\cos\alpha_3}{a_1a_2}=\frac2{a_1a_2a_3}\sum_{i=1}^3a_i\cos\alpha_i=\frac1{R_\triangle^2},
\]
because $\sum a_i\cos\alpha_i=4R_\triangle\sin\alpha_1\sin\alpha_2\sin\alpha_3=a_1a_2a_3/(2R_\triangle^2)$. Since $2R_\triangle$ is not smaller than any side, the remaining part is at most
\[
\frac16\iiint\frac{4\,dm(x)\,dm(y)\,dm(z)}{\max(|x-y|,|x-z|)^2}\le C_0\int\Bigl(1+\int_0^1\frac{m(B_t(x))^2}{t^3}\,dt\Bigr)dm(x) .
\]
By~\eqref{eq:growth} the inner integral is at most $C_0\int_0^1m(B_t(x))t^{-2}dt\le C_0\int|x-z|^{-1}dm(z)$, and by (a) the whole expression is bounded by $C_0\Lambda$. The density of $m$ is bounded for the given smooth domain. Therefore $\mathcal C_\eps\to\mathcal C$ uniformly for $\eps\to0$, and~\eqref{eq:riesz} follows with a constant that does not involve this bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:scalar}]
We estimate the terms in Proposition~\ref{prop:identity}. By~\eqref{eq:scalarA} the term with $\tr(JA)$ is zero. By Lemma~\ref{lem:potential}(c)
\[
\int\bigl(\langle B\xi,\xi\rangle+H\chi^2\bigr)da\le C_0\beta^2\Lambda,
\]
and by~\eqref{eq:pair} for the field $\nn$ and by Lemma~\ref{lem:potential}(b) $|\int\chi\langle T'(\nn),\nn\rangle da|\le C_0|\beta|\Lambda^{1/2}\|T'\|_{L^2}$. The remaining term is $\int\langle\xi,T(\nn)\rangle da$, which we treat without an estimate of $\xi$ in $H^{1/2}$, because this would require one for the products of $\xi_0$ with functions of $\nn$.

Let $\alpha$ be the $1$-form on $TM$ along $\partial N$ with $\alpha=\xi_0$ on $T\partial N$ and $\alpha(V)=0$. Its coefficients are, up to fixed smooth functions of $(x,\rho)$, those of $\xi_0$. With $\alpha_\nn=\alpha(\nn)$ we have
\[
\langle\xi,T(\nn)\rangle=\alpha\bigl(T(\nn)\bigr)-\alpha_\nn\langle T(\nn),\nn\rangle .
\]
By~\eqref{eq:pair} and Lemma~\ref{lem:potential}(a) $|\int\alpha(T(\nn))da|\le C_0|\beta|\Lambda^{1/2}\|T\|_{L^2}$. In the second term we insert~\eqref{eq:rel1}, which is now $\langle T(\nn),\nn\rangle=\dvg\xi+H\varphi$. First
\[
\Bigl|\int\alpha_\nn H\varphi\,da\Bigr|\le\frac18\int H\varphi^2da+C_0\int H|\xi_0|^2da .
\]
It remains to estimate
\[
\int_{\partial N}\alpha_\nn\dvg\xi\,da=-\int_{\partial N}\langle\nabla\alpha_\nn,\xi\rangle da .
\]
In a chart of $S_0$ with coordinates $(x_1,x_2)$ let $\partial_kw$ and $\partial_{jk}w$ be the partial derivatives of $w$. The functions $\alpha_\nn$ and the components of $\xi$ are linear in $(\partial_1w,\partial_2w)$, with coefficients that are smooth functions of $(x,\rho,\nn)$. With a partition of unity the last integral is therefore a sum of integrals
\[
\int g(x)\,\partial_{jk}w\,\partial_lw\,dx,\qquad\text{and of terms bounded by }C_0\int(1+H)|dw|^2dx,
\]
where $g$ is a function with compact support in a chart, $|g|\le C_0$ and $|dg|\le C_0(1+H)$; the terms of the second kind arise when the derivative falls on the coefficients. For all $j,k,l$
\[
\partial_{jk}w\,\partial_lw=\tfrac12\bigl(\partial_j(\partial_kw\,\partial_lw)+\partial_k(\partial_jw\,\partial_lw)-\partial_l(\partial_jw\,\partial_kw)\bigr),
\]
as one sees by carrying out the derivatives. After an integration by parts all these integrals are bounded by $C_0\int(1+H)|dw|^2dx$, and thus by $C_0\beta^2\Lambda$. Altogether
\[
2\Bigl|\int\langle\xi,T(\nn)\rangle da\Bigr|\le\frac14\int H\varphi^2da+C_0|\beta|\Lambda^{1/2}\|T\|_{L^2}+C_0\beta^2\Lambda .
\]
We insert the estimates in Proposition~\ref{prop:identity} and absorb the terms with $T$, $T'$ and $\varphi$, and obtain $\cF\ge\frac12\cE-C_0\beta^2\Lambda$.
\end{proof}

\subsection{Sections of convex functions}
We now prove Proposition~\ref{prop:LlogL}. An estimate for $\int H\log^+H$ follows also from the theorem of De Philippis, Figalli and Savin~\cite{DFS13} on the integrability of second derivatives of solutions of the Monge--Amp\`ere equation. We need to know how the constant depends on $c_+$, and give a proof with explicit exponents. It uses a covering by sections, as in the proofs of such results, with the centred sections of Caffarelli and McCann~\cite{CMc10}. In a projective chart $\partial\Nt$ is the graph of a smooth convex function $u$ on a convex domain $U\subset\R^2$. The function $u$ has a Lipschitz constant bounded by $C_0$, $H$ is comparable to the larger eigenvalue of $D^2u$, and
\begin{equation}\label{eq:detbounds}
C_0^{-1}c\le\det D^2u\le C_0c_+ .
\end{equation}
Finitely many such charts are sufficient, and we may restrict $x$ to smaller domains $U'\subset U$ with compact closure. By Lemma~\ref{lem:class}(c) the modulus of strict convexity of $u$ is uniform. By $c_0$ we denote positive constants that are universal, that is, that depend on nothing.

For $x\in U'$ and $\tau>0$ an open convex set $\Sigma\subset U$ is called a \emph{centred section of depth $\tau$ at $x$} if there is an affine function $l$ with
\[
l(x)=u(x)+\tau,\qquad\Sigma=\{z\in U\mid u(z)<l(z)\},
\]
and if $x$ is the centre of mass of $\Sigma$. For a convex set $\Sigma$ with centre of mass $x$ and $\lambda>0$ let $\lambda\Sigma$ be its image under the homothety with centre $x$ and factor $\lambda$. By John's lemma there is an ellipse $\mathcal B$ with centre $x$ and $\mathcal B\subset\Sigma\subset4\mathcal B$. Let $w_1\le w_2$ be its semi-axes. The area of $\Sigma$ is comparable to $w_1w_2$ with universal constants. If we apply an affine map that maps $\mathcal B$ to the unit disc, we say that $\Sigma$ is \emph{normalized}.

\begin{lemma}\label{lem:sections}
There is a number $\tau_*>0$, bounded from below by $C_0^{-1}$, such that the following holds for $x\in U'$ and $0<\tau\le\tau_*$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a centred section of depth $\tau$ at $x$. The closure of every such section is contained in $U$, and its diameter is bounded by a function of $\tau$ that depends only on $C_0$ and tends to zero with $\tau$.
\item $-3\tau\le u-l\le0$ on $\Sigma$. On $\frac34\Sigma$ the derivative of $u-l$ in the direction of the axis of length $w_i$ is bounded by $c_0\tau/w_i$, and $w_1\ge C_0^{-1}\tau$.
\item If $\Sigma$ and $\Sigma'$ are centred sections at $x$ of depths $\tau$ and $2\tau\le\tau_*$, then $\Sigma\supset c_0\Sigma'$.
\item $\tau^2\le C_0c_+|\Sigma|^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\mathcal J(p)=\int_U(u(x)+\tau+\langle p,z-x\rangle-u(z))^+dz$ for $p\in\R^2$. This function is convex, and it tends to infinity for $|p|\to\infty$, because the integrand is large on a part of a disc around $x$. It is differentiable, since the graph of the strictly convex function $u$ meets every plane in a set of measure zero, and at a minimum
\[
0=\nabla\mathcal J(p)=\int_{\{u<l\}}(z-x)\,dz,\qquad l(z)=u(x)+\tau+\langle p,z-x\rangle .
\]
So $\{u<l\}$ is a centred section. Let $\Sigma$ be any centred section and $z\in\Sigma$. In the plane a chord through the centre of mass is divided by it in a ratio of at least $\frac12$, and therefore $z'=x-\frac12(z-x)$ belongs to the closure of $\Sigma$. Since $u\le l$ at $z$ and at $z'$ and $u(x)=l(x)-\tau$, the function $u$ is at $x$ by at most $\tau$ smaller than its affine interpolation between $z'$ and $z$. By the uniform strict convexity $|z-z'|$ is small if $\tau$ is small. This proves the assertion on the diameter, and the closure of $\Sigma$ is contained in $U$ if $\tau\le\tau_*$. In particular $u=l$ on $\partial\Sigma$.

(b) For $z\in\Sigma$ and $z'$ as above $x=\frac23z'+\frac13z$, and by convexity $-\tau=(u-l)(x)\le\frac23(u-l)(z')+\frac13(u-l)(z)\le\frac13(u-l)(z)$. The bound for the derivatives follows, since every point of $\frac34\Sigma$ is the midpoint of a segment in the direction of the axis whose length is at least $c_0w_i$ and which is contained in $\Sigma$, and $u-l$ is convex with an oscillation of at most $3\tau$. Let $p$ be the gradient of $l$. If $|p|$ were larger than the Lipschitz constant of $u$, then $u-l$ would decrease from $x$ in the direction of $p$ up to the boundary of $U$, and the closure of $\Sigma$ would not be contained in $U$. So $u-l$ has a Lipschitz constant bounded by $C_0$ and is equal to $-\tau$ at $x$. Hence $\Sigma$ contains a disc of radius $C_0^{-1}\tau$ around $x$, and $w_1\ge C_0^{-1}\tau$.

(c) Let $l$ and $l'$ be the affine functions for $\Sigma$ and $\Sigma'$, with the gradients $p$ and $p'$. For $z\in\Sigma'$ and $z_\theta=x+\theta(z-x)$ with $0<\theta\le\frac14$ we have by convexity
\[
u(z_\theta)\le(1-\theta)(l'(x)-2\tau)+\theta l'(z)=u(x)+\langle p',z_\theta-x\rangle+2\theta\tau .
\]
Let $y$ be a point such that $y$ and its reflection $2x-y$ are both of this form. For one of them, say for $y$, $\langle p-p',y-x\rangle\ge0$, and then $u(y)\le u(x)+\langle p,y-x\rangle+\frac12\tau<l(y)$. So $y\in\Sigma$, and since $x$ is the centre of mass of $\Sigma$, the closure of $\Sigma$ contains $x-\frac12(y-x)$. Hence $\frac12(y-x)$ and its negative, added to $x$, both belong to the closure of $\Sigma$. The points $y$ with the property above contain a set $c_0\Sigma'$, because $\Sigma'$ contains an ellipse with centre $x$ that is comparable to it.

(d) This is Lemma~\ref{lem:amp} for $u-l$ and~\eqref{eq:detbounds}.
\end{proof}

\begin{lemma}\label{lem:engulf}
Let $\Sigma$ and $\Sigma'$ be centred sections at $x$ and $x'$ with depths $\tau$ and $\tau'\le2\tau$, where $\tau,\tau'\le\tau_*$, and suppose that $\frac12\Sigma\cap\frac12\Sigma'\ne\emptyset$. Then $\Sigma'\subset\lambda\Sigma$ with $\lambda\le C_0(c_+/c)^{1/2}$.
\end{lemma}
\begin{proof}
We normalize $\Sigma$. Let $l$ and $l'$ be the affine functions for the two sections, let $y\in\frac12\Sigma\cap\frac12\Sigma'$, let $z\in\Sigma'$ and $\lambda=|z-y|$. We have to show that $\lambda\le C_0(c_+/c)^{1/2}$, and may assume that $\lambda\ge1$. Let $W$ be the convex hull of $\frac12\Sigma$ and $z$. All constants in the following inequalities that are not specified are universal.

\emph{Step 1.} The segment $yz$ is contained in $\Sigma'$, and there $-3\tau'\le u-l'\le0$. Therefore $u$ differs on this segment from an affine function by at most $6\tau$. By Lemma~\ref{lem:sections}(b) the derivatives of $u-l$ on $\frac34\Sigma$ are bounded by $c_0\tau$. Let $e(q)=\langle q-y,z-y\rangle/|z-y|^2$ and
\[
l_1=l+\theta e,\qquad\theta=(u-l)(z)-(u-l)(y) .
\]
A first piece of the segment $yz$ of length at least $c_0$ is contained in $\frac34\Sigma$. The change of $u-l$ on it is at most $c_0\tau$, and since $u-l$ is affine on the whole segment up to $6\tau$, $|\theta|\le c_0\lambda\tau$. Hence $|\theta e|\le c_0\tau$ on $\frac12\Sigma$, and
\[
|u-l_1|\le c_0\tau\quad\text{on }\tfrac12\Sigma\text{ and on the segment }yz .
\]

\emph{Step 2.} By convexity $u\le l_1+c_0\tau$ on $W$. We claim that also $u\ge l_1-c_0\tau$ on $W$. Let $q\in W$, $q=(1-t)p+tz$ with $p\in\frac12\Sigma$ and $t\in[0,1]$. There is a universal $\theta_0>0$ such that $p^*=y+\theta_0(y-p)$ belongs to $\frac34\Sigma$. Let $q^*=(1-t)p^*+tz$. Then
\[
(1-t)y+tz=\frac{\theta_0q+q^*}{1+\theta_0} .
\]
At this point of the segment $yz$ we have $u\ge l_1-c_0\tau$, and $u(q^*)\le(1-t)u(p^*)+tu(z)\le l_1(q^*)+c_0\tau$, because the bounds for the derivatives give $|u-l_1|\le c_0\tau$ also at $p^*$. By convexity $\theta_0u(q)+u(q^*)\ge(1+\theta_0)u((1-t)y+tz)$, and the claim follows.

\emph{Step 3.} Let $\mathcal B\subset W$ be an ellipse with $|\mathcal B|\ge c_0|W|$. We return to the original coordinates. On $\mathcal B$ the oscillation of $u-l_1$ is at most $c_0\tau$ and $\det D^2u\ge C_0^{-1}c$. Comparison with the quadratic polynomial that is constant on $\partial\mathcal B$ and has the determinant $C_0^{-1}c$ gives $c^{1/2}|\mathcal B|\le C_0\tau$. By Lemma~\ref{lem:sections}(d) $\tau\le C_0c_+^{1/2}|\Sigma|$. Since $W$ contains the convex hull of a disc of radius $c_0$ and a point at a distance of at least $\frac12\lambda$ from its centre, if $\lambda$ is larger than a universal constant, in the normalized coordinates, $|W|\ge c_0\lambda|\Sigma|$. The three inequalities give $\lambda\le C_0(c_+/c)^{1/2}$. All points of $\Sigma'$ have in the normalized coordinates at most this distance from $y\in\frac12\Sigma$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:LlogL}]
Let $b_1\ge b_2$ be the eigenvalues of $D^2u$ and $R=c_+/c$. We claim that there are constants $t_0\le C_0$ and $C_0$ such that for $t\ge t_0$
\begin{equation}\label{eq:levels}
\int_{U'\cap\{b_1>t\}}b_1\,dx\le C_0R^{1/2}\,t\,\bigl|\{x\in U\mid b_1(x)\ge t/(C_0R)\}\bigr| .
\end{equation}
Then
\[
\int_{U'}b_1\log^+b_1\,dx=\int_1^\infty\frac{dt}t\int_{U'\cap\{b_1>t\}}b_1\,dx\le C_0+C_0R^{1/2}\int_0^\infty\bigl|\{b_1\ge t/(C_0R)\}\bigr|\,dt ,
\]
and the last integral is $C_0R\int_Ub_1\,dx\le C_0R$. Since $H$ is comparable to $b_1$ and finitely many charts are sufficient, the proposition follows.

\emph{Step 1. The choice of the depth.} Let $x\in U'$ with $b_1(x)>t$. For $\tau\to0$ the centred sections at $x$ become similar to the ellipse $\{\langle D^2u(x)y,y\rangle<2\tau\}$, and $\tau/w_1^2$ tends to a limit which is at least $c_0t$. By Lemma~\ref{lem:sections}(b) $\tau/w_1^2\le C_0/\tau$ for all centred sections. Let $\theta_1>0$ be a small universal number, and let $\tau_x$ be the largest number $\tau\le\tau_*/2$ for which there is a centred section of depth $\tau$ at $x$ with $\tau/w_1^2\ge\theta_1t$; the maximum is attained, because limits of centred sections of depths bounded from below are centred sections. Let $\Sigma_x$ be such a section with the depth $\tau_x$. All centred sections of depth $2\tau_x$ satisfy $2\tau_x/w_1^2<\theta_1t$: if $2\tau_x\le\tau_*/2$, by the choice of $\tau_x$, and if $2\tau_x>\tau_*/2$, because the quotient is at most $C_0/\tau_*$, if $t_0$ is sufficiently large. By Lemma~\ref{lem:sections}(c)
\begin{equation}\label{eq:quot}
c_0t\le\frac{\tau_x}{w_1(\Sigma_x)^2}\le c_0't
\end{equation}
with universal constants $c_0$ and $c_0'$, and the number $t_0$ does not depend on $c_+$.

\emph{Step 2. Many points with a large second derivative.} Let $\Sigma=\Sigma_x$, $\tau=\tau_x$, and let $(e_1,e_2)$ be the directions of the axes of lengths $w_1\le w_2$. On each line in the direction $e_2$ the integral of $\partial_{e_2}^2u$ over its intersection with $\frac12\Sigma$ is at most $c_0\tau/w_2$ by Lemma~\ref{lem:sections}(b). Therefore the mean value of $\partial_{e_2}^2u$ over $\frac12\Sigma$ is at most $c_0\tau/w_2^2$, and on at least one half of $\frac12\Sigma$ it is at most $c_0\tau/w_2^2$ with another universal constant. At these points
\[
b_1\ge\partial_{e_1}^2u\ge\frac{\det D^2u}{\partial_{e_2}^2u}\ge\frac{cw_2^2}{C_0\tau} .
\]
By Lemma~\ref{lem:sections}(d) and~\eqref{eq:quot}
\[
\frac{w_2^2}\tau\ge c_0\frac{|\Sigma|^2}{\tau w_1^2}\ge\frac1{C_0c_+}\cdot\frac\tau{w_1^2}\ge\frac t{C_0c_+} .
\]
So $b_1\ge t/(C_0R)$ on at least one half of $\frac12\Sigma$.

\emph{Step 3. The covering.} As in the lemma of Vitali we choose, with depths that decrease up to a factor two, points $x_i$ such that the sets $\frac12\Sigma_{x_i}$ are disjoint and that every set $\frac12\Sigma_x$, for $x\in U'$ with $b_1(x)>t$, meets one of the sets $\frac12\Sigma_{x_i}$ with $\tau_x\le2\tau_{x_i}$. This is possible, because by~\eqref{eq:quot} the areas of the sections are bounded from below in terms of their depths, so that only finitely many disjoint ones have depths larger than a given number. We fix $i$, write $\Sigma_i$, $\tau_i$ for the section at $x_i$, with the semi-axes $w_1\le w_2$ and the affine function $l_i$, and let $\mathcal U$ be the union of the sets $\frac12\Sigma_x$ that are attached to it in this way. By Lemma~\ref{lem:engulf} $\mathcal U$ is contained in $Y=\lambda\Sigma_i$ with $\lambda\le C_0R^{1/2}$.

If $\frac12\Sigma_x$ is attached to $\frac12\Sigma_i$, then on $\frac12\Sigma_x$ the gradient of $u$ differs from that of the affine function of $\Sigma_x$ by at most $c_0\tau_x/w_1(\Sigma_x)$. By~\eqref{eq:quot} this is at most $c_0(t\tau_x)^{1/2}\le c_0(2t\tau_i)^{1/2}\le c_0\tau_i/w_1$. The same estimate holds for $\Sigma_i$, and at a common point of the two sets we can compare both affine functions with $\nabla u$. Hence $|\nabla u-\nabla l_i|\le c_0\tau_i/w_1$ on $\mathcal U$. Let $\tilde u$ be the supremum of the affine functions that are tangent to $u$ at points of $\mathcal U$. It is a convex function on $\R^2$ with $\tilde u=u$ on $\mathcal U$, and its slopes satisfy the same estimate. Therefore
\[
\int_{\mathcal U}b_1\,dx\le\int_{\mathcal U}\Delta u\,dx\le\Delta\tilde u(\overline Y)\le c_0\,\frac{\tau_i}{w_1}\operatorname{length}(\partial Y)\le c_0\lambda\frac{\tau_iw_2}{w_1}\le c_0\lambda t\,|\Sigma_i| ,
\]
where $\Delta\tilde u$ is a measure, and where we used that $\mathcal U$ is open and~\eqref{eq:quot}. The sets $\mathcal U$ cover $U'\cap\{b_1>t\}$. We sum over $i$. By Step~2 $|\Sigma_i|$ is bounded by a constant times the area of the subset of $\frac12\Sigma_i$ on which $b_1\ge t/(C_0R)$, and these subsets are disjoint. This gives~\eqref{eq:levels}.
\end{proof}
\space
\section{Smooth metrics}\label{sec:smooth}

\subsection{The theorem}
Let $\cG$ be the set of equivalence classes of marked domains $(g,X)$ for which $X\colon S\to(M,\m_g)$ is a smooth embedding and the domain is strictly convex, with the $C^\infty$ topology, as in~\cite[Sec.~4.1]{TomZ}. For smooth strictly convex domains the marked domains of~\cite{TomZ} and the dually marked domains of Section~\ref{sec:markings} are the same. Let $\cH^*$ be the space of the smooth metrics $h$ on $S$ with curvature $K_h<1$ for which every closed geodesic that is contractible in $\Mb$ is longer than $2\pi$, with the $C^\infty$ topology. Here a curve in $S=\partial\Mb$ is contractible in $\Mb$ if it is null-homotopic there; it may be essential in $S$. Let
\[
F^*(g,X)=X^*\III .
\]

\begin{theorem}\label{thm:F}
The map $F^*$ is a homeomorphism from $\cG$ onto $\cH^*$. For every path of metrics in $\cH^*$ that is smooth in all variables, the preimages are represented by a path $(g_t,X_t)$ that is smooth in all variables.
\end{theorem}
Theorem~\ref{thm:smoothintro} is a reformulation. The proof follows that of~\cite[Thm.~4.1]{TomZ}, where the corresponding statement for the induced metric is proved. We show that $F^*$ maps $\cG$ into $\cH^*$, that it is a local homeomorphism, and that it is proper.

\subsection{Lengths of closed geodesics}
\begin{proposition}\label{prop:length}
Let $N$ be a compact domain with smooth strictly convex boundary in a hyperbolic manifold. Every closed geodesic of $\III$ that is contractible in $N$ is longer than $2\pi$.
\end{proposition}
\begin{proof}
A closed geodesic that is contractible in $N$ lifts to a closed geodesic of the third fundamental form of $\partial\Nt$. It is given by a closed curve $\nn(\sigma)$ in $\dS$ with $|\nn'|=1$, where $\sigma$ is the arc length. Let $L$ be its smallest period. We suppose that $L\le2\pi$ and derive a contradiction.

\emph{Step 1. The frame.} Let $\xx(\sigma)\in\partial\Nt$ be the corresponding points, $e=\nn'$, and $f$ the unit vector for which $(\nn,e,\xx,f)$ is a positively oriented orthogonal basis of $\R^{3,1}$. The vectors $e$ and $f$ are tangent to $\partial\Nt$ and to the dual surface. We have $\xx'=Ce$, since $\nn'=B\xx'$. The second fundamental form of the dual surface with respect to $\xx$ is $-\langle C\cdot,\cdot\rangle$, and since the curve is a geodesic, with $k=\langle Ce,e\rangle>0$ and $j=\langle Ce,f\rangle$
\begin{equation}\label{eq:frame}
\nn'=e,\qquad\xx'=ke+jf,\qquad e'=-\nn+k\xx,\qquad f'=j\xx .
\end{equation}
A geodesic is determined by its position and its direction. Therefore the pairs $(\nn,e)(\sigma)$ and $(\nn,e)(\sigma')$ are equal only if $\sigma-\sigma'\in L\Z$.

\emph{Step 2. Support inequalities.} Let $\sigma_0\in\R$, let $q$ be one of the null vectors $(\xx+f)(\sigma_0)$ and $(\xx-f)(\sigma_0)$, and let $y(\sigma)=\langle\nn(\sigma),q\rangle$. By~\eqref{eq:frame} $y(\sigma_0)=y'(\sigma_0)=0$ and $y''+y=k\langle\xx,q\rangle<0$, because $\xx$ is time-like and $q$ is a null vector and both are future directed. Hence for $0<t\le\pi$
\[
y(\sigma_0+t)=\int_0^t\sin(t-r)\,(k\langle\xx,q\rangle)(\sigma_0+r)\,dr<0,
\]
and the same is true for $-\pi\le t<0$. Since $L\le2\pi$, this covers a whole period:
\begin{equation}\label{eq:support}
\langle\nn(\sigma),(\xx\pm f)(\sigma_0)\rangle\le0\quad\text{for all }\sigma,\sigma_0,\text{ with equality only for }\sigma-\sigma_0\in L\Z .
\end{equation}

\emph{Step 3. A closed plane curve.} We fix $\sigma_0$ and put $q=(\xx-f)(\sigma_0)$, $y=\langle\nn,q\rangle\le0$ and $\varpi=\xx+f$. Then $\langle\varpi(\sigma),q\rangle<0$ for all $\sigma$. Otherwise the null vectors $\varpi(\sigma)$ and $q$ would be proportional and $y(\sigma)=0$, so that $\sigma-\sigma_0\in L\Z$, but $(\xx+f)(\sigma_0)$ and $(\xx-f)(\sigma_0)$ are not proportional. We define closed curves
\[
w=-\frac{\varpi}{\langle\varpi,q\rangle},\qquad\mathsf t=e+\langle e,q\rangle w,\qquad\mathsf m=\nn+y\,w .
\]
The set $\mathcal P=\{z\in\R^{3,1}\mid\langle z,z\rangle=0,\ \langle z,q\rangle=-1\}$ is, with the induced metric, a Euclidean plane, and $\langle z,z'\rangle=-\frac12|z-z'|^2$ for $z,z'\in\mathcal P$. The vectors $\mathsf t$ and $\mathsf m$ are orthogonal to $w$ and $q$ and form an orthonormal basis of the tangent plane of $\mathcal P$ at $w$. From~\eqref{eq:frame} we get $\varpi'=ke+j\varpi$, and then
\begin{equation}\label{eq:plane}
w'=\alpha\,\mathsf t,\qquad\mathsf m'=(1+y\alpha)\,\mathsf t,\qquad\alpha=-\frac k{\langle\varpi,q\rangle}>0 .
\end{equation}
We orient $\mathcal P$ such that the rotation by $+\pi/2$ maps $\mathsf m$ to $\mathsf t$. The frame $(\mathsf m,\mathsf t)$ turns over one period by the angle
\begin{equation}\label{eq:turn}
\vartheta=\int_0^L(1+y\alpha)\,d\sigma=L+\int_0^Ly\alpha\,d\sigma<L\le2\pi ,
\end{equation}
where the strict inequality follows from~\eqref{eq:support}. The angle $\vartheta$ is a multiple of $2\pi$. We show that $\vartheta=2\pi$, which is a contradiction.

\emph{Step 4. Discs.} Since $w$ is a positive multiple of $\xx+f$ and $\nn=\mathsf m-yw$, \eqref{eq:support} gives for all $\sigma,\sigma_1$
\[
0\ge\langle w(\sigma),\nn(\sigma_1)\rangle=\langle w(\sigma)-w(\sigma_1),\mathsf m(\sigma_1)\rangle-\tfrac12|y(\sigma_1)|\,|w(\sigma)-w(\sigma_1)|^2 .
\]
In other words, $w(\sigma)$ does not belong to the open disc $\mathcal D(\sigma_1)$ of radius $1/|y(\sigma_1)|$ that touches the tangent of the curve $w$ at $w(\sigma_1)$ from the side of $\mathsf m(\sigma_1)$; if $y(\sigma_1)=0$, this is an open half-plane. This does not imply that the curve $w$ is convex or lies on one side of its tangents, and the next step uses only the discs.

\emph{Step 5. The pushed curve is simple.} Let $0<\eps<1/\max|y|$ and $w_\eps=w+\eps\,\mathsf m$. By~\eqref{eq:plane} $w_\eps'=((1-\eps|y|)\alpha+\eps)\,\mathsf t$, so $w_\eps$ is a regular closed curve with unit tangent vector $\mathsf t$. Suppose that $w_\eps(\sigma)=w_\eps(\sigma')=z$. The closed disc of radius $\eps$ around $z$ is contained in the closure of $\mathcal D(\sigma)$ and meets its boundary only in $w(\sigma)$. The point $w(\sigma')$ belongs to this disc, and by Step~4 it does not belong to $\mathcal D(\sigma)$. Hence $w(\sigma')=w(\sigma)$. It follows that $\mathsf m(\sigma')=\mathsf m(\sigma)$ and $\mathsf t(\sigma')=\mathsf t(\sigma)$, and $\nn(\sigma')=\nn(\sigma)+bw(\sigma)$ with $b=y(\sigma)-y(\sigma')$. Because $\Nt$ is convex, $\langle\xx(\sigma'),\nn(\sigma)\rangle\le0$ and $\langle\xx(\sigma),\nn(\sigma')\rangle\le0$. As $\langle\xx,\nn\rangle=0$ at $\sigma$ and at $\sigma'$, these inequalities are
\[
-b\langle\xx(\sigma'),w(\sigma)\rangle\le0,\qquad b\langle\xx(\sigma),w(\sigma)\rangle\le0 .
\]
Both scalar products are negative, and therefore $b=0$. So $\nn(\sigma')=\nn(\sigma)$, and $\xx(\sigma')=\xx(\sigma)$, since $\Nt$ is strictly convex. The vector $\varpi$ is the multiple of $w$ with $\langle\varpi,\xx\rangle=-1$, so that $f(\sigma')=f(\sigma)$, and $\mathsf t(\sigma')=\mathsf t(\sigma)$ gives $e(\sigma')=e(\sigma)$. By Step~1 $\sigma-\sigma'\in L\Z$.

\emph{Step 6. The sign.} By the theorem of Hopf~\cite{Hopf35} on the rotation of the tangent of a simple closed curve $\vartheta=\pm2\pi$, with the positive sign if the interior is on the left of the curve, that is, on the side of $-\mathsf m$. Since $y(\sigma_0)=0$, Step~4 with $\sigma_1=\sigma_0$ gives $\langle w(\sigma)-w(\sigma_0),\mathsf m(\sigma_0)\rangle\le0$, and hence
\[
\langle w_\eps(\sigma)-w_\eps(\sigma_0),\mathsf m(\sigma_0)\rangle\le\eps\bigl(\langle\mathsf m(\sigma),\mathsf m(\sigma_0)\rangle-1\bigr)\le0\qquad\text{for all }\sigma .
\]
The curve $w_\eps$ lies on the side of $-\mathsf m(\sigma_0)$ of its tangent at $w_\eps(\sigma_0)$, and so does its interior. Therefore $\vartheta=2\pi$, in contradiction to~\eqref{eq:turn}.
\end{proof}

\subsection{Openness}
\begin{proposition}\label{prop:local}
The map $F^*\colon\cG\to\cH^*$ is a local homeomorphism, and smooth paths in $\cH^*$ have locally smooth lifts.
\end{proposition}
\begin{proof}
We describe the changes that are necessary in~\cite[Sec.~4.2--4.4]{TomZ}, where the statement is proved for the induced metric with the shape operator as the unknown. Here the unknown is $C=B^{-1}$.

\emph{The equations.} Let $S_l$ be a component of $S$ of genus $p$, $h$ a metric on $S_l$ with curvature $K_h<1$ and Levi-Civita connection $\nabla^h$. We consider self-adjoint positive endomorphism fields $C$ with
\begin{equation}\label{eq:gcdual}
d^{\nabla^h}C=0,\qquad\det C=1-K_h .
\end{equation}
Let $\mathcal S=TS_l\oplus\R\,\nn\oplus\R\,\mathsf f$ be the bundle with the Lorentzian metric for which $\nn$ is a unit space-like and $\mathsf f$ a unit time-like vector and the sum is orthogonal, with the connection
\[
D^C_\zeta\nn=\zeta,\qquad D^C_\zeta\mathsf f=C\zeta,\qquad D^C_\zeta\upsilon=\nabla^h_\zeta\upsilon-h(\zeta,\upsilon)\,\nn+h(C\zeta,\upsilon)\,\mathsf f .
\]
It is a metric connection. If $C$ is self-adjoint and $\det C=1-K_h$, its curvature is $\pm\mathsf f\wedge d^{\nabla^h}C$, by the same computation as in~\cite[(4.3)]{TomZ}. Solutions of~\eqref{eq:gcdual} therefore correspond to flat connections. For a solution the parallel transport identifies $\mathsf f$ with an equivariant immersion of the universal cover of $S_l$ into $\HH^3$, whose induced metric is $h(C\cdot,C\cdot)$, whose normal vector is $\nn$, whose shape operator is $C^{-1}$ and whose third fundamental form is $h$. Conversely smooth strictly convex surfaces give solutions. The correspondence is smooth in $(h,C)$.

\emph{The linearization.} For a solution $C$ let $\Psi P=d^{\nabla^h}P$ on the self-adjoint endomorphisms $P$ with $\tr(\adj(C)P)=0$. As in~\cite[Sec.~4.2]{TomZ}, where only the positivity of the endomorphism is used, $\Psi$ is elliptic, can be deformed through elliptic operators to the operator $\bar\partial$ on quadratic differentials, and has the index $6p-6$. The cokernel is given by the solutions $\zeta$ of
\begin{equation}\label{eq:cokerdual}
\Lie_\zeta h=\psi\,h(C\cdot,\cdot)
\end{equation}
with a function $\psi$. This is equation~(4.4) in~\cite{TomZ} with $C$ in place of the shape operator, and the discussion of its solutions there applies: a solution that is not zero has only isolated zeros, of positive index. If $p\ge2$, there is none except zero, $\Psi$ is onto, and $\dim\ker\Psi=6p-6$. Suppose now that $C$ belongs to a domain in $(M,\m_g)$. For $\zeta$ as in~\eqref{eq:cokerdual} a variation of the boundary for which the variation of the normal vector is $\zeta-\frac\psi2\mathsf f$ satisfies $\dot h=0$, since the variation of the normal vector by $\upsilon\,\mathsf f$ changes $h$ by $2\upsilon\,h(C\cdot,\cdot)$. If $p=0$, then $M$ is a ball, and by Corollary~\ref{cor:rigid} the solutions of~\eqref{eq:cokerdual} are the tangential parts of the fields $\kappa(\nn)$ with $\kappa\in\so(3,1)$. If $p=1$, then $M$ is a solid torus; the solutions have no zeros unless they vanish, their space has at most the dimension two, and it contains the tangential parts of the fields $\kappa(\nn)$ with $\kappa\in\zz(g)$. In both cases the map from $\kappa$ to the tangential part of $\kappa(\nn)$ is injective: if this part is zero, $\kappa(\nn)=\upsilon\,\mathsf f$ and $\upsilon C=0$, so $\kappa(\nn)=0$ at all points, and the normal vectors span $\R^{3,1}$. The dimension of the cokernel is therefore $6$ for $p=0$ and $2$ for $p=1$.

\emph{The obstruction.} For $p\ge2$ the implicit function theorem gives a smooth family of solutions of~\eqref{eq:gcdual} of dimension $6p-6$ for every metric close to $h$. For $p\le1$ it gives the solutions of the system in which $d^{\nabla^h}C$ is only required to belong to a finite dimensional space that represents the cokernel, and one has to show that these solutions satisfy~\eqref{eq:gcdual}. The proof of~\cite[Prop.~4.3]{TomZ} applies with one change. There the curvature of the connection is paired with the parallel sections $\kappa$ of $\so(\mathcal S)$, that is, with all $\kappa\in\so(3,1)$ for $p=0$ and with $\kappa\in\zz(g)$ for $p=1$. Here this pairing is the pairing of $d^{\nabla^h}C$ with the tangential part of $\kappa(\mathsf f)$. Let $\ast$ be the complex structure of $\so(3,1)$. It preserves $\zz(g)$, and $\kappa(\mathsf f)^\top=\pm J\bigl((\ast\kappa)(\nn)\bigr)^\top$, since $\ast$ exchanges the bivectors $\mathsf f\wedge\zeta$ and $J\zeta\wedge\nn$ up to the sign. By the description of the cokernel the pairings with all $\kappa$ detect every element of the finite dimensional space. The other steps, in particular the splitting of the $1$-forms with values in $\so(\mathcal S)$ and the fact that $\zz(g)$ is abelian for $p=1$, do not involve the special form of the connection.

\emph{Matching of the holonomies.} It remains to choose the solutions on the components such that their holonomies are those of a structure $g\in\CC$. As in the proof of~\cite[Prop.~4.5]{TomZ} the number of unknowns is equal to the number of equations. The linearization is injective: an element of its kernel defines, after a change by Killing fields on the components, a deformation of the domain with $\dot h=0$ and with the given variation of $C$, and by Corollary~\ref{cor:rigid} this variation and that of $g$ vanish. The implicit function theorem gives for every metric $h$ close to a given one $h_*=F^*(g_*,X_*)$ exactly one solution close to $(g_*,C_*)$, with smooth dependence on parameters. The corresponding immersion of the compact surface $S$ in $(M,\m_g)$ is close to $X_*$ in $C^2$. Hence it is an embedding onto the boundary of a smooth strictly convex domain. The conclusion is the same as there.
\end{proof}

\subsection{Properness}\label{sec:proper}
\begin{proposition}\label{prop:proper}
Let $(g_n,X_n)\in\cG$ and suppose that $h_n=F^*(g_n,X_n)$ converges to $h$ in $\cH^*$. Then a subsequence of $(g_n,X_n)$ converges in $\cG$.
\end{proposition}
\begin{proof}
Let $N_n$ be the domains. The extrinsic curvature is $K_e=1/(1-K_{h_n})$. Hence there are constants $0<c\le c_+$ with
\begin{equation}\label{eq:pinch}
c\le K_e\le c_+\quad\text{on }\partial N_n\text{ for all }n,
\end{equation}
and by~\eqref{eq:Hda} the areas for the induced metric and for the third fundamental form are comparable, while no bound for the diameters of the domains is assumed.

\emph{Step 1. Limits have interior points.} Let $x_n\in\partial\Nt_n$. We apply isometries of $\HH^3$ that move $x_n$ to a fixed point, and after passing to a subsequence $\Nt_n$ converges to a closed convex set $\Omega$ in the Hausdorff sense on compact sets. We claim that $\Omega$ has interior points.

If $\Omega$ is a point, then $\Nt_n$ is contained in a small ball. So $N_n$ is a ball whose area tends to zero, but by the theorem of Gauss and Bonnet $4\pi\le\int K_e\,da\le c_+\area(\partial N_n)$.

If $\Omega$ is contained in a plane but not in a geodesic, then near a point in its relative interior $\partial\Nt_n$ consists in a projective chart of the graphs of a convex and of a concave function that converge to the same affine function. Their Monge--Amp\`ere measures tend to zero, in contradiction to~\eqref{eq:pinch}.

Suppose that $\Omega$ is a segment, a ray or a complete geodesic $\ell$. Let $P_r$, for $r$ in an interval of length $\delta_0\le1$, be the planes orthogonal to $\Omega$ at the points of a compact arc in the relative interior of $\Omega$. For large $n$ they intersect $\Nt_n$ in small discs, bounded by closed convex curves $\gamma_r$, and the part of $\partial\Nt_n$ over the arc is a thin tube. Let $\kappa_r$ be the curvature of $\gamma_r$ in $P_r$, $\varepsilon_1$ the unit tangent vector of $\gamma_r$, $\varepsilon_2$ a unit tangent vector of $\partial\Nt_n$ orthogonal to $\varepsilon_1$, and $\omega$ the angle between $\nn$ and $P_r$. The support planes of $\Nt_n$ at the points of the tube converge to planes that contain $\Omega$. Hence $\omega\to0$ uniformly, and the area element is $(1+o(1))\,d\sigma\,dr$, where $\sigma$ is the arc length on $\gamma_r$. Since $\II(\varepsilon_1,\varepsilon_1)=\kappa_r\cos\omega$ and $\int_{\gamma_r}\kappa_r\,d\sigma$ is $2\pi$ plus the area bounded by $\gamma_r$ in $P_r$, the integral of $\II(\varepsilon_1,\varepsilon_1)$ over the tube tends to $2\pi\delta_0$. By Lemma~\ref{lem:measures}(b) the integral of $H$ over the tube tends to $2\pi\delta_0$ as well. Therefore the integral of $\II(\varepsilon_2,\varepsilon_2)$ tends to zero, and by the inequality of Cauchy and Schwarz, applied to $|\II(\varepsilon_1,\varepsilon_2)|\le(\II(\varepsilon_1,\varepsilon_1)\II(\varepsilon_2,\varepsilon_2))^{1/2}$, so does the integral of $|\II(\varepsilon_1,\varepsilon_2)|$. There is a number $r$, depending on $n$, for which the integral of $|\II(\varepsilon_1,\varepsilon_2)|$ over $\gamma_r$ is $o(1)$. For the curve $\gamma=\gamma_r$ we obtain
\begin{equation}\label{eq:slice}
\operatorname{length}_{\III}(\gamma)\le\int_\gamma\bigl(\II(\varepsilon_1,\varepsilon_1)+|\II(\varepsilon_1,\varepsilon_2)|\bigr)d\sigma\le2\pi+o(1),\qquad\int_\gamma|k_g|\,d\sigma=\int_\gamma\kappa_r|\sin\omega|\,d\sigma=o(1),
\end{equation}
where $k_g$ is the geodesic curvature of $\gamma$ in $\partial\Nt_n$ with the induced metric.

If $\Omega$ is a segment or a ray, we choose the arc close to an end point of $\Omega$. The plane of $\gamma$ cuts off from $\partial\Nt_n$ a disc $\mathcal D$ that is contained in a small neighbourhood of a segment, because $\Nt_n$ is connected, and whose area tends to zero. By the theorem of Gauss and Bonnet and~\eqref{eq:slice} $\int_{\mathcal D}K_e\,da=2\pi+\area(\mathcal D)-\int_\gamma k_g\,d\sigma\to2\pi$, in contradiction to the upper bound in~\eqref{eq:pinch}.

There remains the case that $\Omega=\ell$ is a complete geodesic. Here the condition on the closed geodesics is used. The closed curve $\gamma$ bounds a disc in $\Nt_n$, and its image under $X_n^{-1}$ is a closed curve in $S$ that is contractible in $\Mb$ and whose length for $h$ is at most $2\pi+o(1)$. The lengths of the closed geodesics of $h$ that are contractible in $\Mb$ and not longer than $3\pi$ form a compact set, so that all of them are at least $l_0>2\pi$. If the closed curve is not null-homotopic in $S$, a shortest curve in its free homotopy class is a closed geodesic of $h$ that is contractible in $\Mb$ and has at most the length $2\pi+o(1)<l_0$, a contradiction. If it is null-homotopic in $S$, it has a closed lift, which bounds a disc $\mathcal D$ in the universal cover $\widetilde S$ of the component of $S$; if this is a sphere, $\mathcal D$ may be any of the two discs. The curve $\gamma$ is simple and null-homotopic in $\partial\Nt_n$, which is covered by $\widetilde S$. It bounds a disc there, and the disc lifts to $\mathcal D$; so we may regard $\mathcal D$ as a subset of $\partial\Nt_n$. As above
\[
\int_{\mathcal D}da^*=\int_{\mathcal D}K_e\,da=2\pi+\area(\mathcal D)-o(1)\ge2\pi+\frac1{c_+}\int_{\mathcal D}da^*-o(1),
\]
and hence
\begin{equation}\label{eq:bigdisc}
\int_{\mathcal D}da^*\ge2\pi\Bigl(1+\frac1{c_+}\Bigr)-o(1).
\end{equation}
Let $\theta<1$ be so close to $1$ that the metric $\theta^2h$ has curvature at most $1$, that its closed geodesics that are contractible in $\Mb$ are longer than $2\pi$, and that $\theta^2(1+1/c_+)>1$. The universal cover $\widetilde S$ with the metric $\theta^2h$ is then a $\mathrm{CAT}(1)$ space by the theorem of Cartan, Hadamard and Gromov, Lemma~\ref{lem:cat}(a), since its closed geodesics are null-homotopic in $S$. For large $n$ the length of the lift for this metric is smaller than $2\pi$. By the majorization theorem of Reshetnyak, Lemma~\ref{lem:cat}(c), there are a convex region $\mathcal Q$ of the unit sphere, bounded by a curve of the same length, and a $1$-Lipschitz map from $\mathcal Q$ to $\widetilde S$ whose restriction to the boundary is a parametrization of the lift. The area of $\mathcal Q$ is smaller than $2\pi$. The image of the map contains a disc $\mathcal D$ bounded by the lift; otherwise the lift would be contractible in the complement of a point of $\mathcal D$, or in the complement of two points, one in each disc, if $\widetilde S$ is a sphere. So the area of this disc is smaller than $2\pi\theta^{-2}$ for the metric $h$ and at most $2\pi\theta^{-2}+o(1)$ for $h_n$. This contradicts~\eqref{eq:bigdisc}.

\emph{Step 2. Bounds for all derivatives.} By Step~1 and a compactness argument there is $r_0>0$ such that for all $n$ and $x\in\partial\Nt_n$ the set $\Nt_n$ contains a ball of radius $r_0$ at a distance of at most one from $x$. The surfaces $\partial\Nt_n$ are therefore in projective charts around $x$ graphs of convex functions $u_n$ over discs of a fixed radius, with a common Lipschitz constant, and $\det D^2u_n$ is bounded from above and from below by positive constants. By Lemma~\ref{lem:strict} and compactness the $u_n$ are uniformly strictly convex on smaller discs, and by the theorem of Caffarelli~\cite{Caf91}, see~\cite[Thm.~2.14]{DF13}, they are bounded in $C^{1,\delta}$ for some $\delta>0$. In particular $|\nn(x)-\nn(x')|\le C|x-x'|^\delta$. The normal vectors near $\nn(x)$ form a space-like graph over a set of a definite size with uniform bounds, by the uniform strict convexity, so that the distance of $\nn(x)$ and $\nn(x')$ for $\III$ is at most $C|\nn(x)-\nn(x')|$. Since $h_n\to h$, the function $K_e=1/(1-K_{h_n})$ satisfies a Lipschitz condition for this distance. Hence $\det D^2u_n$ is bounded in a H\"older space, and by~\cite{Caf90b}, see~\cite[Thm.~2.19]{DF13}, applied to the sections of $u_n$, the functions $u_n$ are bounded in $C^{2,\delta'}$. The metrics $\III$ are then bounded in $C^{0,\delta'}$ in the coordinate of the graph, and bounded from below. The inverse of $X_n$, composed with isothermal coordinates of $h_n$, has harmonic components with respect to this metric, and is bounded in $C^{1,\delta'}$ by the Schauder estimates for equations in divergence form~\cite[Ch.~8]{GT01}. So $K_e$ is bounded in $C^{1,\delta'}$ as a function on the graph, and we can differentiate the equation for $u_n$ and repeat the argument. All derivatives of $u_n$ and of the inverse of $X_n$ are bounded, and since $X_n$ is an isometry from $h_n$ to $\III$, those of $X_n$ as well.

\emph{Step 3. Conclusion.} The endomorphisms $C_n=B_n^{-1}$ are bounded with all derivatives on $S$, together with their inverses. For a subsequence the induced metrics $h_n(C_n\cdot,C_n\cdot)$ on $S$ converge smoothly to a metric, whose curvature is the limit of $K_e-1\ge c-1>-1$. By~\cite[Prop.~4.7]{TomZ}, which excludes a degeneration of the hyperbolic structures and of the markings, a subsequence of $(g_n,X_n)$ converges in $\cG$.
\end{proof}

\subsection{End of the proof}
\begin{lemma}\label{lem:simply}
The space $\cH^*$ is open in the space of all smooth metrics on $S$. It is connected and simply connected.
\end{lemma}
\begin{proof}
Let $h\in\cH^*$, and suppose that there are metrics $h_n\to h$ with closed geodesics that are contractible in $\Mb$ and have length at most $2\pi$. Their lengths are at least twice the injectivity radius and therefore bounded from below. A subsequence converges to a closed geodesic of $h$ of length at most $2\pi$, which is homotopic to its approximations and hence contractible in $\Mb$, a contradiction. So $\cH^*$ is open.

If $h\in\cH^*$ and $b\ge1$, then $bh\in\cH^*$, since the curvature is divided by $b$ and lengths are multiplied by $b^{1/2}$. Let $h_y$ be a continuous family of metrics in $\cH^*$ with $y$ in a compact space, and let $h_*$ be a fixed metric. The metrics $(1-r)h_y+rh_*$, $0\le r\le1$, form a compact family. Their curvatures are bounded from above, and their closed geodesics have lengths bounded from below. There is $b_1\ge1$ such that $b_1$ times each of them belongs to $\cH^*$. We first deform $h_y$ to $b_1h_y$ by increasing the factor and then to $b_1h_*$ by the linear family. Every such family can therefore be contracted in $\cH^*$. A similar argument is~\cite[Lemma~8.1]{Sch06}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
By Proposition~\ref{prop:length} $F^*$ maps $\cG$ into $\cH^*$. It is a proper local homeomorphism by Propositions~\ref{prop:local} and~\ref{prop:proper}. The space $\cG$ is connected and not empty by~\cite[Prop.~4.8]{TomZ}, and $\cH^*$ is connected and simply connected by Lemma~\ref{lem:simply}. The covering argument in~\cite[Sec.~4.8]{TomZ} uses only these facts. It shows that $F^*$ is a homeomorphism, and that smooth paths have smooth lifts.
\end{proof}
\space
\section{Approximation and the path}\label{sec:path}

\subsection{Smooth domains close to a given one}\label{sec:approx}
Let $N$ be a compact convex domain in $(M,\m_g)$ that belongs to $\V(c)$ with $0<c\le1$, and let $\Xh\colon S\to\pN$ be a homeomorphism such that $(g,\Xh)$ is a dually marked domain.

\begin{proposition}\label{prop:approx}
There are smooth strictly convex domains $N^j$ in $(M,\m_g)$ and diffeomorphisms $\Xh^j\colon S\to\ps N^j$, $j=1,2,\dots$, with the following properties. The domains $N^j$ converge to $N$ in the Hausdorff sense, and $K_e\ge c/3$ on $\partial N^j$ for all $j$. The $(g,\Xh^j)$ are dually marked domains, and $\Xh^j\to\Xh$ uniformly. The distance functions of the metrics $(\Xh^j)^*\III$ on $S$ converge uniformly to that of $\Xh^*d^*$.
\end{proposition}
The domains, for whose extrinsic curvatures there is no uniform upper bound, are obtained as solutions of an equation of prescribed curvature between two parallel domains.

\begin{proof}
\emph{Step 1. Parallel domains.} Let $\varrho$ be the distance from $N$, $N_r=\{\varrho\le r\}$ and $t=\tanh r$ for $0<r<1$. By Lemma~\ref{lem:measures}(c) there are finite measures $\Theta_0,\Theta_1,\Theta_2\ge0$ on $\pN$ such that under the homeomorphism $\pi_r\colon\pN\to\partial N_r$ the area and the measure $\mu_K$ of $\partial N_r$ correspond to
\[
\cosh^2r\,(\Theta_0+t\Theta_1+t^2\Theta_2)\quad\text{and}\quad\cosh^2r\,(t^2\Theta_0+t\Theta_1+\Theta_2) .
\]
Here $\Theta_0$ is the area of $\partial N$, lifted to the set of the points with only one support plane, and $\Theta_2$ is the area for $\III$, so that $\mu_K(A)=\Theta_2(\pi^{-1}(A))$. From $\mu_K\ge c\,da$ we get $\Theta_2\ge c\,\Theta_0$: over points with several support planes $\Theta_0$ vanishes, and on the other set $\pi$ is injective. Hence
\[
t^2\Theta_0+t\Theta_1+\Theta_2-c(\Theta_0+t\Theta_1+t^2\Theta_2)=(1-c)t\,\Theta_1+(1-ct^2)\Theta_2-(c-t^2)\Theta_0\ge0 .
\]
This is clear for $t^2\ge c$, and for $t^2<c$ the expression is at least $(1-ct^2-1+t^2/c)\Theta_2\ge0$. So $\mu_K\ge c\,da$ on $\partial N_r$. A ball of radius $r$ that is contained in $N_r$ touches $\partial N_r$ at any given point. It follows that $\partial N_r$ is of class $C^{1,1}$ and that $K_e\le\coth^2r$ almost everywhere. Therefore
\begin{equation}\label{eq:parallel}
c\le K_e\le\coth^2(r_0/4)=:c_+\quad\text{almost everywhere on }\partial N_r\text{ for }r_0/4\le r\le r_0 .
\end{equation}

\emph{Step 2. A class of convex sets.} Let $r_0>0$ be small. Let $k$ be a smooth function on $M$ with values in $[c/3,3c_+]$ such that $k\ge\frac32c_+$ where $\varrho\le0.3\,r_0$, and $k\le c/2$ where $\varrho\ge0.7\,r_0$. We say that a compact convex domain $A\subset M$ satisfies $K_e(\partial A)\ge k$ in the viscosity sense if the following holds: if $A'$ is a set with boundary of class $C^2$ and positive definite second fundamental form near a point $x\in\partial A\cap\partial A'$ and $A'\subset A$ near $x$, then the extrinsic curvature of $\partial A'$ at $x$ is at least $k(x)$. In a projective chart, in which $\partial A$ is the graph of a convex function $u$ and $A$ lies above it, the inequality is
\begin{equation}\label{eq:visc}
\det D^2u\ge\Phi(x,u,Du),\qquad\Phi=k\,G_1,
\end{equation}
in the viscosity sense, where $G_1$ is a smooth positive function; that is, every function $\zeta$ of class $C^2$ with $D^2\zeta>0$ that touches $u$ from above at a point satisfies the inequality there. By adding $\eps|x-x_0|^2$ to $\zeta$ and letting $\eps\to0$ one sees that it is equivalent to admit functions with $D^2\zeta\ge0$. Let $\mathcal A$ be the set of all compact convex domains $A$ with $N_{r_0/4}\subset A\subset N_{r_0}$ and $K_e(\partial A)\ge k$ in the viscosity sense. By~\eqref{eq:parallel} and Lemma~\ref{lem:viscosity} $N_{0.8r_0}\in\mathcal A$. The supremum of a family of functions that satisfy~\eqref{eq:visc} satisfies~\eqref{eq:visc} as well, if it is finite. Hence the intersection $A_0$ of all $A\in\mathcal A$ belongs to $\mathcal A$, and $N_{r_0/4}\subset A_0\subset N_{0.8r_0}$. We show that $\partial A_0$ is smooth with $K_e=k$.

\emph{Step 3. A local Dirichlet problem.} Let $r_0$ be so small that near every point of $\partial N$ the boundaries of all convex domains between $N$ and $N_{r_0}$ are, in the universal cover, graphs over a disc of a projective chart with a common Lipschitz constant, and that the points between these graphs belong to the chart. Let $U$ be a disc of radius $r_1$ in such a chart, with centre $0$, and let $u$ and $v$ be the functions of $A_0$ and of $N_{r_0/4}$ on $U$. Then $u\le v$. Let $R>\max(\Lip u,\Lip v)$, let $\pi_R$ be the nearest point projection of $\R^2$ to the ball of radius $R$, and $\Phi_R(x,w,p)=\Phi(x,w,\pi_R(p))$. We may assume that $|u|\le\frac12$ and $|v|\le1$ on $U$. For $|w|\le1$ the function $\Phi_R$ is bounded by a constant $\Phi_1$, and it is bounded from below by a positive constant and Lipschitz continuous in $(w,p)\in[-1,1]\times\R^2$ with a constant $C_1$. All these constants may depend on $r_0$, but not on $r_1$. We consider the problem
\begin{equation}\label{eq:dirichlet}
\det D^2w=\Phi_R(x,w,Dw)\text{ in }U,\qquad w=u\text{ on }\partial U,
\end{equation}
for convex functions $w$. By Lemma~\ref{lem:dirichlet}(a) the problems $\det D^2w_*=\Phi_1$ and $\det D^2w^*=0$ with the boundary values $u$ have convex solutions. By the comparison principle $w^*\ge u$, and by Lemma~\ref{lem:dirichlet}(b) $w_*\ge w^*-|U|\Phi_1^{1/2}\ge-1$ for small $r_1$. Moreover $w^*\le\max_{\partial U}u\le1$. The set of the convex functions $\bar w$ on $U$ with $w_*\le\bar w\le w^*$ is therefore contained in the set of functions with $|\bar w|\le1$. For $\bar w$ in this set let $w$ be the convex solution of $\det D^2w=\Phi_R(x,\bar w,D\bar w)$ with $w=u$ on $\partial U$. By the comparison principle $w_*\le w\le w^*$. The map $\bar w\mapsto w$ is continuous for uniform convergence, since the gradients of uniformly converging convex functions converge almost everywhere, and by Lemma~\ref{lem:dirichlet}(b). Its image is relatively compact in $C(\overline U)$, since the functions are uniformly Lipschitz on compact subsets of $U$ and lie between $w_*$ and $w^*$. By Schauder's fixed point theorem~\eqref{eq:dirichlet} has a solution $w$. It is strictly convex by Lemma~\ref{lem:strict}, and by the theorems of Caffarelli quoted in Section~\ref{sec:proper} it is of class $C^{2,\delta}$ in $U$.

\emph{Step 4. Comparison.} We claim that $u\le w\le v$ if $r_1$ is small. Let $c_1>0$ be a constant with $\tr D^2w\ge2c_1$, which exists since $\det D^2w$ is bounded from below. Suppose that $b=\max(u-w)>0$, and put $\lambda=b/(2r_1^2)$. On $\partial U$ the function $u-w+\lambda|x|^2$ is at most $b/2$, and it is at least $b$ at some interior point. It has a maximum at an interior point $x_0$. The function $w-\lambda|x|^2$, plus a constant, touches $u$ from above at $x_0$. Therefore $u$ is differentiable at $x_0$ and $D^2w-2\lambda\id\ge0$ there, and by~\eqref{eq:visc}
\[
\det(D^2w-2\lambda\id)\ge\Phi(x_0,u(x_0),Du(x_0))=\Phi_R(x_0,u(x_0),Du(x_0)).
\]
The eigenvalues of $D^2w(x_0)$ are at least $2\lambda$, so that $4\lambda^2\le\lambda\tr D^2w$ and
\[
\det(D^2w-2\lambda\id)=\det D^2w-2\lambda\tr D^2w+4\lambda^2\le\Phi_R(x_0,w,Dw)-2\lambda c_1 .
\]
At $x_0$ we have $0<u-w\le b$ and $|Du-Dw|=2\lambda|x_0|\le2\lambda r_1$. It follows that $2\lambda c_1\le C_1(b+2\lambda r_1)=C_1\lambda(2r_1^2+2r_1)$, which is false if $r_1$ is small.

Suppose now that $b=\max(w-v)>0$. Since $w=u\le v$ on $\partial U$, the function $w-v+\lambda|x|^2$ with $\lambda=b/(2r_1^2)$ has a maximum at an interior point $x_0$, and $w+\lambda|x|^2$, plus a constant, touches $v$ from below at $x_0$. By~\eqref{eq:parallel} and Lemma~\ref{lem:viscosity} $\det(D^2w+2\lambda\id)\le c_+G_1(x_0,v,Dv)$ at $x_0$. The point $(x_0,w(x_0))$ lies above the graph of $v$, that is, in $N_{r_0/4}$, where $k\ge\frac32c_+$. Hence
\[
\det(D^2w+2\lambda\id)\ge\det D^2w+4\lambda c_1\ge c_+G_1(x_0,w,\pi_R(Dw))+4\lambda c_1 .
\]
Since $|Dv|<R$ and $G_1(x,w,\pi_R(p))$ is Lipschitz continuous in $(w,p)$, this gives $4\lambda c_1\le C_1(b+2\lambda r_1)$ with another constant $C_1$, and again a contradiction for small $r_1$.

From $w\ge u$, from $w=u$ on $\partial U$ and from the convexity of $w$ we get $|Dw|\le\Lip u<R$, because on the ray from $x\in U$ to a point $q\in\partial U$ the slope of $w$ at $x$ is at most $(w(q)-w(x))/|q-x|\le(u(q)-u(x))/|q-x|$. So $w$ solves the equation $\det D^2w=\Phi(x,w,Dw)$, and by elliptic regularity it is smooth in $U$.

\emph{Step 5. Smoothness of $A_0$.} We replace $u$ by $w$ over $U$, and do the same over the images of $U$ under the group $\Gamma$, which are disjoint if $r_1$ is small. The new function $u'$ satisfies $u'\ge u$. It is convex near the points of $\partial U$, because the affine functions that support $u$ at these points also support $u'$. The preimage of the new domain in $\HH^3$ is therefore closed, connected and locally convex, and hence convex. A function of class $C^2$ that touches $u'$ from above at a point of $\partial U$ touches also $u$ from above at this point. So the new domain belongs to $\mathcal A$; it contains $N_{r_0/4}$ because $w\le v$. It is contained in $A_0$, and by the definition of $A_0$ it is equal to $A_0$. Therefore $u=w$ in $U$, and $A_0$ has a smooth boundary with $K_e=k\ge c/3$.

\emph{Step 6. The limit.} We apply this with $r_0=1/j$ for large $j$ and obtain the domains $N^j$, which converge to $N$ and belong to $\V(c/3)$. By Lemma~\ref{lem:class}(c) the surfaces $\ps N^j$ have, as subsets of $\dS$, uniformly continuous tangent planes. They converge to $\pN$ in the sense of $C^1$, and their metrics $\III$ converge uniformly if the surfaces are written as graphs over common domains. We fix a small $\eps>0$. The $C^{1,1}$ surfaces $\partial N^j_\eps$ converge to $\partial N_\eps$, and by projection along a transversal smooth vector field we obtain homeomorphisms $\partial N_\eps\to\partial N^j_\eps$ that converge uniformly to the identity. With $\pi_\eps$ and the corresponding maps for $N^j$ they define homeomorphisms $\pN\to\ps N^j$ that converge uniformly to the identity, and since a homeomorphism between closed smooth surfaces is a uniform limit of diffeomorphisms, see~\cite[Sec.~5.4]{TomZ}, there are diffeomorphisms $\Xh^j$ that converge uniformly to $\Xh$ and are in the class of the marking.

It remains to show the convergence of the distances. On small discs in the dual surfaces we compare $\pN$ and $\ps N^j$ by projections along a transversal field in $\dS$. By the $C^1$ convergence they are bi-Lipschitz maps for the metrics $\III$ with constants that tend to one, and they are uniformly close to the maps constructed above. Since a shortest curve can be divided into a bounded number of short pieces, the distance functions converge uniformly.
\end{proof}

\subsection{Uniformization}
Let $(g_1,\Xh^1)$ and $(g_2,\Xh^2)$ be as in Theorem~\ref{thm:marked}, with the domains $N^1,N^2\in\V(c)$, $0<c\le1$. For $i=1,2$ let $N^{i,j}$ and $\Xh^{i,j}$ be the domains and the maps of Proposition~\ref{prop:approx}, and let
\[
h^{i,j}=(\Xh^{i,j})^*\III .
\]
These are smooth metrics on $S$. Their curvatures satisfy
\begin{equation}\label{eq:curvh}
-L\le K<1,\qquad L=\frac3c-1,
\end{equation}
and for $j\to\infty$ their distance functions converge uniformly to that of $d$, for $i=1$ and for $i=2$. By Theorem~\ref{thm:F} $h^{i,j}\in\cH^*$.

Let $\kappa_0\in\{1,0,-1\}$ be the sign of the Euler characteristic of a component of $S$. For each $i$ and $j$ there are, as in~\cite[Sec.~6.2]{TomZ}, a model metric $\sg^{i,j}$ of curvature $\kappa_0$ on $S$, a diffeomorphism $\Phi^{i,j}$ of $S$ that is isotopic to the identity, and a function $u^{i,j}$ with
\[
\Phi^{i,j}_*h^{i,j}=e^{2u^{i,j}}\sg^{i,j} ;
\]
on tori the area of $\sg^{i,j}$ is one and $\Phi^{i,j}$ fixes a point, and on spheres it fixes three points.

\begin{lemma}\label{lem:unif}
There are a smooth metric $\sg$, a homeomorphism $\Phi$ of $S$ and a function $u\in C^1(S)$ such that for $i=1$ and for $i=2$
\[
\sg^{i,j}\to\sg\text{ smoothly},\quad\Phi^{i,j}\to\Phi\text{ and }(\Phi^{i,j})^{-1}\to\Phi^{-1}\text{ uniformly},\quad u^{i,j}\to u\text{ in }C^1 .
\]
The map $\Phi$ is an isometry from $(S,d)$ to $S$ with the metric $e^{2u}\sg$. The curvature and the area measures of $h^{i,j}$ converge weakly to finite measures $\omega_d$ and $da_d$, and $-L\,da_d\le\omega_d\le da_d$.
\end{lemma}
\begin{proof}
By~\eqref{eq:curvh} and since a uniform limit of metrics of curvature at least $-L$ on $S$ has curvature at least $-L$ in the sense of Alexandrov, $d$ has bounded integral curvature. The convergence of the measures follows from~\cite[Thm.~A.2]{Ric18}; it is a theorem of Alexandrov and Zalgaller~\cite{AZ67}. The inequality for the limits follows from~\eqref{eq:curvh}. In particular $\omega_d$ has no atoms, since $da_d$ has none.

The first two assertions, for the metrics $(L+1)h^{i,j}$, are the statement of~\cite[Prop.~6.3]{TomZ}. There it is formulated for the boundary metrics of approximating domains, but its proof uses only that the curvatures are larger than $-1$, that the distance functions converge uniformly to that of one metric, that the curvature and area measures converge weakly, and that the limit of $(K+1)\,da$ has no atoms of mass at least $2\pi$. Moreover the proof shows that the functions $e^{2u^{i,j}}$ are bounded in $L^q$ for some $q>1$ and that $\Phi$ is an isometry onto $S$ with the metric $e^{2u}\sg$. The functions $-\Delta u^{i,j}=K e^{2u^{i,j}}-\kappa_0$ are then bounded in $L^q$ by~\eqref{eq:curvh}. Hence $u^{i,j}$ is bounded, and so are $\Delta u^{i,j}$, and $u^{i,j}$ in $W^{2,p}$ for all $p<\infty$. The limit of every subsequence that converges in $C^1$ is determined by $d$, $\Phi$ and $\sg$.
\end{proof}

\subsection{The curvature of the dual metric}
We now explain the assumption $N\in\V(c)$ in terms of the dual metric; this explanation is not needed for the proof of the theorems. Let $N$ be any compact convex domain with interior points in $(M,\m_g)$. For $0<r<1$ the domain $N_r$ belongs to $\V(\tanh^2r)$, by~\eqref{eq:Steinerr} below. Its dual metric is defined on $\ps N_r$, and we transport it to $\pN$ by the homeomorphism $(x,n)\mapsto(\exp_x(rn),n_r)$, where $n_r$ is the normal vector of $N_r$. Let $d_r$ be the metric on $\pN$ that we obtain. We define
\[
d^*=\lim_{r\to0}d_r .
\]
Here and in the following we consider each component of $\pN$ separately; between different components the distances are infinite. The limit exists, because $d_r$ increases with $r$, as we show in Step~2 of the proof below. There we also show that $d^*$ is the infimum of $\int|\dot n|\,dt$ over the Lipschitz curves $(x,n)$ in $\pN$ with given end points. It is finite and satisfies the triangle inequality, but it may vanish for pairs of different points, for example if the boundary has a flat face. We say that $d^*$ \emph{has curvature at least $k$} if it is a metric that induces the topology of $\pN$, if it has bounded integral curvature, and if its curvature measure is at least $k$ times its area measure.

\begin{proposition}\label{prop:curv}
Let $0<c\le1$. The domain $N$ belongs to $\V(c)$ if and only if $d^*$ has curvature at least $1-1/c$. In this case $d^*$ is the dual metric that was defined in Section~\ref{sec:class}.
\end{proposition}
\begin{proof}
Let $\Theta_0,\Theta_1,\Theta_2$ be the measures of Lemma~\ref{lem:measures}(c) for $N$, and $t=\tanh r$. We regard measures on $\partial N_r$ and on $\ps N_r$ as measures on $\pN$. The area of $\partial N_r$ and $\mu_K$ of $\partial N_r$ are
\begin{equation}\label{eq:Steinerr}
\Theta_0^r=\cosh^2r\,(\Theta_0+t\Theta_1+t^2\Theta_2),\qquad\Theta_2^r=\cosh^2r\,(t^2\Theta_0+t\Theta_1+\Theta_2),
\end{equation}
and $\Theta_2^r-t^2\Theta_0^r=\cosh^2r\,((t-t^3)\Theta_1+(1-t^4)\Theta_2)\ge0$, so that $N_r\in\V(t^2)$.

\emph{Step 1. Elements of $\V(c)$.} Let $N\in\V(c)$. We apply Proposition~\ref{prop:approx} and Lemma~\ref{lem:unif} with $N^1=N^2=N$ and with the dual metric of Section~\ref{sec:class}. The area measures of $\III$ for the approximations $N^{1,j}$ converge to $\Theta_2$ and their areas to $\Theta_0$, by Step~1 of the proof of Lemma~\ref{lem:measures}, and $\Xh^{1,j}\to\Xh$ uniformly. By~\eqref{eq:Hda} the dual metric of $N$ has the area measure $\Theta_2$ and the curvature measure $\Theta_2-\Theta_0$. Since $\Theta_2\ge c\,\Theta_0$, as we have seen in the proof of Proposition~\ref{prop:approx}, its curvature measure is at least $(1-1/c)\Theta_2$.

By the same proof $N_r\in\V(c)$ for all $r$. The surfaces $\ps N_r$ converge to $\pN$, and by Lemma~\ref{lem:class}(c) they converge in the sense of $C^1$. As in the last step of the proof of Proposition~\ref{prop:approx} $d_r$ converges uniformly to the dual metric of $N$, which is therefore equal to $d^*$. This proves one direction and the last assertion.

\emph{Step 2. Monotonicity.} Let $N$ be arbitrary and $0<r<r'<1$, and put $b=r'-r$. Then $N_{r'}=(N_r)_b$. The boundary of $N_r$ is of class $C^{1,1}$, and the nearest point projection $\partial N_{r'}\to\partial N_r$ is Lipschitz continuous. A Lipschitz curve in $\ps N_{r'}$ on which the footpoint is a Lipschitz function as well is of the form $n'=\cosh b\,n+\sinh b\,x$, where $(x,n)$ is a Lipschitz curve in $\ps N_r$. For two elements $(x,n),(\hat x,\hat n)$ of the normal bundle of a convex set we have $\langle\hat n-n,\hat x-x\rangle=-\langle\hat n,x\rangle-\langle n,\hat x\rangle\ge0$. Therefore $\langle\dot n,\dot x\rangle\ge0$ almost everywhere on the curve, and $|\dot n'|^2\ge\cosh^2b\,|\dot n|^2\ge|\dot n|^2$. On $\ps N_{r'}$ the footpoint is a Lipschitz function of the normal vector: the shape operator of $\partial N_{r'}$ is at least $\tanh r'$ almost everywhere, so in a projective chart $\partial N_{r'}$ is the graph of a function $u$ of class $C^{1,1}$ with $D^2u\ge b_0\id$ almost everywhere for some $b_0>0$. The function $u-\frac{b_0}2|x|^2$ is convex, and therefore $|Du(x)-Du(\hat x)|\ge b_0|x-\hat x|$. Hence every Lipschitz curve in $\ps N_{r'}$ is of the kind considered, and $d_r\le d_{r'}$.

The same computation with $r=0$ shows that $\int|\dot n'|\,dt\ge\int|\dot n|\,dt$ for the curve $(x,n)$ in $\pN$ that corresponds to a Lipschitz curve $(x',n')$ in $\ps N_{r'}$; it is Lipschitz, since $x=\cosh r'\,x'-\sinh r'\,n'$ and $n=\cosh r'\,n'-\sinh r'\,x'$. Conversely let $(x,n)$ be a Lipschitz curve in $\pN$. The derivatives $\dot x$ and $\dot n$ are orthogonal to $x$ and $n$ almost everywhere, and the length of the corresponding curve in $\ps N_r$ is at most $\cosh r\int|\dot n|\,dt+\sinh r\int|\dot x|\,dt$. For $r\to0$ we see that $d^*$ is the infimum of $\int|\dot n|\,dt$ over the Lipschitz curves $(x,n)$ in $\pN$ with given end points, for every $N$.

\emph{Step 3. The other direction.} Suppose that $d^*$ has curvature at least $1-1/c$. The functions $d_r$ are continuous and decrease to the continuous function $d^*$ on the compact space $S'\times S'$ for $r\to0$, for every component $S'$ of $\pN$. By the theorem of Dini the convergence is uniform. In particular $d^*$ is a path metric on each component of $\pN$. By Step~1, applied to $N_r\in\V(t^2)$, the metric $d_r$ has the area measure $\Theta_2^r$ and the curvature measure $\Theta_2^r-\Theta_0^r$. Their total variations are bounded, and by~\eqref{eq:Steinerr} they converge to $\Theta_2$ and $\Theta_2-\Theta_0$. By~\cite[Thm.~A.2]{Ric18} the limits are the area measure and the curvature measure of $d^*$. By assumption $\Theta_2-\Theta_0\ge(1-1/c)\Theta_2$, that is, $\Theta_2\ge c\,\Theta_0$. The images of $\Theta_0$ and $\Theta_2$ under $\pi$ are the area and $\mu_K$. Hence $\mu_K\ge c\,da$.
\end{proof}
If $N$ is not orientable, the proposition holds as well. Let $\widehat N$ be the orientation covering. The condition~\eqref{eq:class}, the measures $\Theta_i$ and the metrics $d_r$ lift to $\widehat N$. The lift of a point has two elements, and the distance $d_r$ of two points is the minimum of the distances of their lifts. Hence $d^*$ is a metric that induces the topology of $\pN$ if this is true for $\widehat N$. Conversely, suppose that it is true for $N$, and that two different points $p,q$ of $\ps\widehat N$ have the distance zero in the limit. Then they are the two lifts of one point of $\pN$, and curves from $p$ to $q$ whose length for $d_r$ tends to zero project to curves that are not contained in a small disc around this point, a contradiction. The assertions on the measures are local.

The title of this paper refers to the usual notion of curvature bounded below, that of Alexandrov. The relation is as follows. The domain $N$ belongs to $\V(c)$ for some $c>0$ if and only if $d^*$ is a metric that induces the topology of $\pN$ and has curvature bounded from below in the sense of Alexandrov. Indeed, if $N\in\V(c)$ with $c\le1$, then $d^*$ is a uniform limit of smooth metrics of curvature at least $1-3/c$, as we have seen in the proof of Lemma~\ref{lem:unif}. Conversely a metric on a surface that has curvature at least $k$ in the sense of Alexandrov has bounded integral curvature, and its curvature measure is at least $k$ times its area measure, see~\cite[Sec.~2.1]{TomZ} and the reference given there; we may assume that $k\le0$, and Proposition~\ref{prop:curv} applies with $c=1/(1-k)$. For the curvature measure we have obtained the exact constant $1-1/c$, without claiming that it is also the best constant for the bound in the sense of Alexandrov.

\subsection{The path of metrics}
Let $0<\tau_0<1$ and $\psi_j=(\Phi^{2,j})^{-1}\circ\Phi^{1,j}$. These diffeomorphisms of $S$ are isotopic to the identity, and $\psi_j\to\id$ uniformly. We join $h^{1,j}$ to $\psi_j^*h^{2,j}$ by a path that consists of three legs. The first is
\[
(1+t^3)\,h^{1,j},\qquad0\le t\le\tau_0^{1/3},
\]
the second one, constructed below, joins $(1+\tau_0)h^{1,j}$ to $(1+\tau_0)\psi_j^*h^{2,j}$, and the third is the path $(1+t^3)\psi_j^*h^{2,j}$, with $t$ decreasing from $\tau_0^{1/3}$ to $0$. On the first and the third leg the metrics have, with $\tau=t^3$, the curvature
\begin{equation}\label{eq:legcurv}
-L\le K<\frac1{1+\tau},\qquad\text{so that}\qquad\frac c3\le\frac1{1-K}\le\frac{1+\tau}\tau,
\end{equation}
they belong to $\cH^*$, and
\begin{equation}
s=\beta\id,\qquad\beta=\pm\frac{3t^2}{1+t^3} .
\end{equation}

\emph{The second leg.} We fix $j$ and omit it. For $i=1,2$ let $\sg^i=\sg^{i,j}$, $u^i=u^{i,j}+\frac12\log(1+\tau_0)$, and let $K^i$ and $da^i$ be the curvature and the area element of $e^{2u^i}\sg^i$. The metric $e^{2u^i}\sg^i$ is isometric to $(1+\tau_0)h^{i,j}$, and
\begin{equation}\label{eq:Ki}
-L\le K^i\le1-\eps_0,\qquad\eps_0=\frac{\tau_0}{1+\tau_0} .
\end{equation}
Let $\delta_j$ be a sequence that tends to zero and bounds $\|u^1-u^2\|_{C^1}$ and the distance of $\sg^1$ and $\sg^2$ in $C^3$. We choose a path $\sg_t$, $0\le t\le1$, of metrics of curvature $\kappa_0$ from $\sg^1$ to $\sg^2$ that is smooth in all variables and whose first and second derivatives with respect to $t$ are bounded by $C\delta_j$ in $C^2$. The $2$-forms $\omega^i=K^i\,da^i$ have on each component the integral $2\pi$ times the Euler characteristic. Let $\omega_t=(1-t)\omega^1+t\omega^2$, and let $u_t$ be the solution of
\begin{equation}\label{eq:ut}
-\Delta_{\sg_t}u_t\,da_{\sg_t}=\omega_t-\kappa_0\,da_{\sg_t}
\end{equation}
whose integral with respect to $da_{\sg_t}$ on each component depends linearly on $t$ and has for $t=0$ and $t=1$ the values that belong to $u^1$ and $u^2$. By the theorem of Gauss and Bonnet there is exactly one such solution. It is smooth in all variables, $u_t=u^1$ for $t=0$, and $u_t=u^2$ for $t=1$. We define
\[
h_t=(\Phi^{1,j})^*(e^{2u_t}\sg_t),\qquad0\le t\le1 .
\]
Then $h_0=(1+\tau_0)h^{1,j}$ and $h_1=(1+\tau_0)\psi_j^*h^{2,j}$, and $\omega_t$ is the curvature form of $e^{2u_t}\sg_t$.

\begin{lemma}\label{lem:leg}
Let $\tau_0$ be fixed. There is a constant $C$ that does not depend on $j$ such that on the second leg $|s|+|\dot s|\le C\delta_j$, with the norms defined by $h_t$. For large $j$ the metrics $h_t$ belong to $\cH^*$, and their curvature satisfies $-2L-1\le K\le1-\frac14\tau_0$.
\end{lemma}
\begin{proof}
On a surface $-\Delta_\sg u\,da_\sg=-d(*_\sg du)$ with the star operator on $1$-forms. We write $*_t$ for that of $\sg_t$, and a dot is the derivative with respect to $t$. By~\eqref{eq:ut} and Lemma~\ref{lem:unif} the functions $\Delta_{\sg_t}u_t$ are bounded, and $du_t$ is bounded in all $L^p$, $p<\infty$. Differentiating~\eqref{eq:ut} we obtain
\begin{equation}\label{eq:utdot}
-d(*_td\dot u_t)=d(\dot*_tdu_t)+\omega^2-\omega^1-\kappa_0\,\tfrac{\partial}{\partial t}da_{\sg_t},
\end{equation}
and $\omega^2-\omega^1=-d(*_{\sg^2}du^2-*_{\sg^1}du^1)+\kappa_0(da_{\sg^2}-da_{\sg^1})$. The right side of~\eqref{eq:utdot} is the sum of the differential of a $1$-form that is bounded by $C\delta_j$ in $L^p$ for every $p<\infty$ and of a $2$-form that is bounded by $C\delta_j$. Therefore $\dot u_t$ is bounded by $C\delta_j$ in $W^{1,p}$ for every $p<\infty$, up to a constant on each component, which is of the same order by the condition on the integrals, and hence in $C^0$. Differentiating once more we get for $\ddot u_t$ the same kind of equation with the right side $2d(\dot*_td\dot u_t)+d(\ddot*_tdu_t)-\kappa_0\frac{\partial^2}{\partial t^2}da_{\sg_t}$, and $|\ddot u_t|\le C\delta_j$. Since $s=2\dot u_t\id+\sg_t^{-1}\dot\sg_t$, transported by $\Phi^{1,j}$, the first assertion follows.

In particular $|u_t-u^i|\le C\delta_j$, and by~\eqref{eq:Ki}
\[
\omega_t\le(1-\eps_0)\bigl((1-t)\,da^1+t\,da^2\bigr)\le(1-\eps_0)(1+C\delta_j)\,e^{2u_t}da_{\sg_t} .
\]
For large $j$ the curvature is at most $1-\frac12\eps_0\le1-\frac14\tau_0$. The lower bound is obtained in the same way.

\emph{The lengths.} Let $\kappa=1/(1+\tau_0)<1$. By~\eqref{eq:legcurv} for $\tau=0$ the metric $(1+\tau_0)h^{1,j}$ has curvature at most $\kappa$, and since $h^{1,j}\in\cH^*$, its closed geodesics that are contractible in $\Mb$ are longer than $2\pi\kappa^{-1/2}$. By Lemma~\ref{lem:cat}(a) the universal cover of $S$ with this metric is a $\mathrm{CAT}(\kappa)$ space, and by Lemma~\ref{lem:cat}(b) the same is true for the metric $(1+\tau_0)d$. Suppose that for a sequence $j\to\infty$ there are numbers $t_j$ and closed geodesics of $h_{t_j}$ that are contractible in $\Mb$ and not longer than $2\pi$. We have $h_{t_j}\to(1+\tau_0)d$ uniformly, as metrics after the application of $\Phi^{1,j}$ and as distance functions. The lengths of the geodesics are bounded from below. For those that are essential in $S$ this is clear. A short closed geodesic that is null-homotopic in $S$ contains a simple loop, with at most one corner, that bounds a disc of small area, and by the theorem of Gauss and Bonnet the integral of the curvature over this disc is at least $\pi$. This is impossible, since the curvature is less than one. By Lemma~\ref{lem:klingenberg} the injectivity radius of $h_{t_j}$ is bounded from below by some $r_2>0$. The geodesics consist therefore of overlapping shortest arcs of a fixed length, and such arcs converge to shortest arcs. After passing to a subsequence we obtain a closed local geodesic of $(S,(1+\tau_0)d)$ of positive length at most $2\pi$ that is contractible in $\Mb$. If it is null-homotopic in $S$, it lifts to a closed local geodesic of the universal cover, and its length is at least $2\pi\kappa^{-1/2}>2\pi$ by Lemma~\ref{lem:cat}(b), a contradiction. If it is essential in $S$, then a shortest curve in its free homotopy class for the metric $(1+\tau_0)h^{1,j}$ is a closed geodesic that is contractible in $\Mb$ and not longer than $2\pi+o(1)$. This contradicts the lower bound $2\pi\kappa^{-1/2}$.
\end{proof}

By Theorem~\ref{thm:F} the metrics of the three legs are the third fundamental forms $X_t^*\III$ for a path $(g_t,X_t)$ in $\cG$ that is continuous and smooth on each leg and that begins with $(g_1,\Xh^{1,j})$. Here we use $t$ for the parameters on all legs. The end of the path and $(g_2,\Xh^{2,j}\circ\psi_j)$ have the same third fundamental form $\psi_j^*h^{2,j}$, and by the injectivity of $F^*$, that is, the uniqueness for smooth metrics, which we use only for the beginning and for the end of the path,
\begin{equation}\label{eq:end}
\text{the end of the path is equivalent to }(g_2,\Xh^{2,j}\circ\psi_j) .
\end{equation}
\space
\section{End of the proof}\label{sec:proof}

We continue with the notation of Section~\ref{sec:path} and prove Theorem~\ref{thm:marked}. Let $N_t$ be the domain of $(g_t,X_t)$, and let $\Xh_t\colon S\to\ps N_t$ be the corresponding map. All constants $C$ in this section depend only on $(g_1,\Xh^1)$, on $c$ and on the neighbourhood in Section~\ref{sec:nbhd}, and not on $\tau_0$, $j$ and $t$. Constants that also depend on $\tau_0$ are denoted by $C(\tau_0)$.

\subsection{A neighbourhood}\label{sec:nbhd}
We choose a chart of $\CC$ around $g_1$ and the metrics $\m_g$ as in~\cite[Sec.~5.1]{TomZ}. For $\delta>0$ let $\U_\delta$ be the set of the marked smooth strictly convex domains $(g,X)$ for which $|g-g_1|\le\delta$ in this chart and the Hausdorff distance of the domain $N$ from $N^1$ is at most $\delta$, with respect to $\m_{g_1}$. We fix a small $\delta$. The domains in $\U_\delta$ contain a fixed ball and are contained in a fixed compact set, and limits of such domains are compact convex domains with interior points. The boundaries are uniformly Lipschitz in the sense of Section~\ref{sec:sobolev}, their areas are bounded from above and from below, and by~\eqref{eq:growth} $\int H\,da\le C$.

In~\cite[Sec.~5]{TomZ} a neighbourhood is defined by a bound for the distance of the maps $X$ and not of the domains. The proofs of~\cite[Lemmas~5.1 and~5.2]{TomZ} use only the properties of the domains in $\U_\delta$ that we have just listed. Hence there is a constant $C$ such that
\begin{equation}\label{eq:control}
|v|+\|U\|_{H^1(N)}+\int_{\partial N}|U|\,da\le C\|\dot\m(v)+\Lie_U\m_g\|_{L^2(N)}
\end{equation}
for $(g,X)\in\U_\delta$, $v\in T_g\CC$ and all vector fields $U\in H^1(N)$ that are orthogonal to $\zz(g)$ in $L^2(N)$.

By~\eqref{eq:legcurv} and Lemma~\ref{lem:leg} the extrinsic curvature $K_e=1/(1-K_{h_t})$ of $\partial N_t$ satisfies
\begin{equation}\label{eq:Kpath}
K_e\ge\frac c6\text{ on all legs},\quad K_e\le\frac{1+\tau}\tau\text{ on the first and third leg},\quad K_e\le\frac4{\tau_0}\text{ on the second leg};
\end{equation}
here $2+2L=6/c$ by~\eqref{eq:curvh}. In particular $N_t\in\V(c/6)$, and the constants $C_0$ in Section~\ref{sec:scalar}, with $c/6$ in place of $c$, are of the kind described above as long as $(g_t,X_t)\in\U_\delta$. On the second leg the boundaries of the domains in $\U_\delta$ are uniformly of class $C^{1,\theta}$, where $\theta>0$ and the bounds depend on $\tau_0$, by~\eqref{eq:Kpath} and by the theorem of Caffarelli~\cite{Caf91}, see~\cite[Thm.~2.14]{DF13}; the uniform strict convexity that is needed there follows from Lemma~\ref{lem:class}(c).

\subsection{The velocity}
Let $(g_t,X_t)$ be on one of the legs, and let $\cE$ be the energy~\eqref{eq:energy} of its derivative, for a field $\xi$ as in Proposition~\ref{prop:scalar} on the first and third leg and as in Proposition~\ref{prop:lower} on the second leg. We write $\dot g=v$ for the variation of the structure and regard $\dot X$ as a vector field along $\partial N_t$ in $(M,\m_{g_t})$.

If $\Gamma$ is elementary, the maps $X_t$ are determined only up to isometries of $(M,\m_{g_t})$. We use the moving frame of~\cite[Sec.~5.3]{TomZ}: we may compose $X_t$ with isometries $a_t$ that depend continuously on $t$ and smoothly on each leg, with $a_t=\id$ at the beginning of the path, so that the field $U$ in the following lemma is orthogonal to $\zz(g_t)$ in $L^2(N_t)$. This does not change the metrics $h_t$, and~\eqref{eq:end} remains true.

\begin{lemma}\label{lem:velocity}
There is a smooth vector field $U$ on $N_t$ with
\[
\dot\m(v)+\Lie_U\m_{g_t}=-2T'\ \text{ in }N_t,\qquad\dot X=U-\eta-\chi\,\nn\ \text{ on }\partial N_t .
\]
\end{lemma}
\begin{proof}
Let $(u,\frac12\curl u)$ be the section on the universal cover that describes the variation of the developing map for the direction $v$, so that $\Lie_u\m_{g_t}=\dot\m(v)$. The position vector of the boundary has the derivative $\dot\xx=u+\dot X$. By~\eqref{eq:split}, multiplied by $\mathrm i^{-1}$, where $\mathrm i^{-1}(P,Q)=(-Q,P)$, the form with the translational part $a$, that is, $\cD(\dot\xx,w)$ in the notation of Section~\ref{sec:bform}, is equal to
\begin{equation}\label{eq:back}
(-T',T)+\cD(-W,Z)
\end{equation}
on $\partial N_t$. The closed form $(-T',T)$ on $N_t$ represents the class of the deformation. So there is a vector field $U$ on $N_t$ such that $(-T',T)=\cD(u+U,w')$ for a section $w'$ on the universal cover, and $U$ is unique up to elements of $\zz(g_t)$. Since $T'$ is symmetric, $\sym D(u+U)=-T'$, which is the first equation. By~\eqref{eq:back} the difference of the sections $(\dot\xx,w)$ and $(u+U-W,w'+Z)$ is parallel on each component of the universal cover of $\partial N_t$, or, what is the same, it is a Killing field of $\HH^3$ for each lift of a component $S_l$. The translational part of the difference is $\dot X-U+W$, which is defined on $\partial N_t$. The Killing field therefore commutes with the image of $\pi_1(S_l)$ in $\Gamma$. If $\Gamma$ is non-elementary, then by~\cite[Lemma~4.4]{TomZ} this image is non-elementary, and the Killing field is zero. If $\Gamma$ is elementary, there is only one component, the Killing field belongs to $\zz(g_t)$, and we can add it to $U$.
\end{proof}

\begin{lemma}\label{lem:speed}
If $(g_t,X_t)\in\U_\delta$, then on all legs
\[
|\dot g_t|+\int_{\partial N_t}|\dot X_t|\,da\le C\bigl(\cE^{1/2}+\max_{\partial N_t}|\chi|\bigr) .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:velocity} and~\eqref{eq:control} $|\dot g_t|+\int|U|\,da\le2C\|T'\|_{L^2}\le2C\cE^{1/2}$. The smaller eigenvalue of $B$ is at least $K_e/H$, since the larger one is at most $H$. By~\eqref{eq:Kpath} therefore
\[
\int_{\partial N_t}|\eta|\,da\le\Bigl(\int\langle B\eta,\eta\rangle da\Bigr)^{1/2}\Bigl(\int\frac H{K_e}\,da\Bigr)^{1/2}\le C\cE^{1/2} .
\]
The integral of $|\chi|$ is at most $C\max|\chi|$.
\end{proof}

\subsection{The displacement}
Suppose that the path is contained in $\U_\delta$ on an interval $I$ of parameters that begins at the beginning of the path.

\emph{The first leg.} Here $s=\beta\id$ with $0\le\beta\le3t^2$ and $|\dot\beta|\le Ct$. By~\eqref{eq:Kpath} and Proposition~\ref{prop:LlogL} $\Lambda\le C\tau^{-3/2}=Ct^{-9/2}$, and by Proposition~\ref{prop:scalar} $\cE\le2\cF+Ct^{4-9/2}$ and $|\chi|\le Ct^2$. Let $t_0=\tau_0^{1/3}$. By Proposition~\ref{prop:upper}, applied to $I\cap[r,t_0]$ with $r\to0$, and since $\int H\,da\le C$,
\[
\int_{I\cap[0,t_0]}\cF\,dt\le C\Bigl(\max\beta+\int_0^{t_0}(|\dot\beta|+\beta^2)\,dt\Bigr)\le Ct_0^2 .
\]
The metrics are smooth for $t=0$ as well, for given $j$, so that no problem arises for $r\to0$. We obtain $\int\cE\,dt\le C(t_0^2+t_0^{1/2})\le Ct_0^{1/2}$ and, by the inequality of Cauchy and Schwarz,
\begin{equation}\label{eq:disp1}
\int_{I\cap[0,t_0]}\Bigl(|\dot g_t|+\int_{\partial N_t}|\dot X_t|\,da\Bigr)dt\le C\bigl(t_0^{1/2}\,t_0^{1/4}+t_0^3\bigr)\le C\tau_0^{1/4} .
\end{equation}
The same estimate holds for the part of $I$ in the third leg, since $\cF$ is quadratic in the velocity and does not change if the direction of the path is reversed.

\emph{The second leg.} By Lemma~\ref{lem:leg} $|s|+|\dot s|\le C(\tau_0)\delta_j$. The constants in Proposition~\ref{prop:lower} depend on $\tau_0$ but not on $j$. With Proposition~\ref{prop:upper} the integral of $\cE$ over the leg is at most $C(\tau_0)(\delta_j+\delta_j^2)$, and $|\chi|\le C(\tau_0)\delta_j$. Hence the integral on the left side of~\eqref{eq:disp1}, taken over the part of $I$ in the second leg, is at most $C(\tau_0)\delta_j^{1/2}$ for large $j$.

Together we have, for $j\ge j_0(\tau_0)$,
\begin{equation}\label{eq:total}
\int_I\Bigl(|\dot g_t|+\int_{\partial N_t}|\dot X_t|\,da\Bigr)dt\le C\tau_0^{1/4} .
\end{equation}

\subsection{The path stays close to the initial domain}\label{sec:exit}
For $t<t'$ in $I$ the volume of the symmetric difference of $N_t$ and $N_{t'}$ is at most a constant times the integral of $\int_{\partial N_r}|\dot X_r|\,da$ over $r\in[t,t']$, because the domains change only by the motion of their boundaries. The domains in $\U_\delta$ are convex, contain a fixed ball and lie in a fixed compact set. If the volume of the symmetric difference of two such domains tends to zero, their Hausdorff distance tends to zero, uniformly on $\U_\delta$ by compactness.

Let $0<\delta'\le\delta$. By~\eqref{eq:total} there is $\tau_1(\delta')>0$ such that for $\tau_0\le\tau_1(\delta')$ and all sufficiently large $j$, depending on $\tau_0$, the following holds: as long as the path is contained in $\U_\delta$, $|g_t-g_1|$ and the Hausdorff distance of $N_t$ and $N^1$ are smaller than $\delta'$. Here we have also used that $N^{1,j}\to N^1$. The path begins in $\U_{\delta'}$. If it left $\U_{\delta'}$, this estimate would be violated at the first exit. Therefore the whole path is contained in $\U_{\delta'}$, and~\eqref{eq:total} holds for the whole path.

\subsection{The markings}
The estimate~\eqref{eq:total} controls the maps $X_t$ only in the mean with respect to the area of $\partial N_t$, which vanishes on the parts of $S$ that correspond to vertices and edges. Let $\omega_d$ and $da_d$ be the measures of Lemma~\ref{lem:unif} and
\[
\nu=da_d-\omega_d,\qquad0\le\nu\le(1+L)\,da_d .
\]
By~\eqref{eq:Hda} the area elements $da_{i,j}$ of $\partial N^{i,j}$, pulled back to $S$ by $X^{i,j}$, are equal to $(1-K)$ times the area elements of $h^{i,j}$, and converge weakly to $\nu$. On the other hand the areas of $\partial N^{1,j}$ converge weakly to that of $\partial N^1$, and $X^{1,j}\to X^1$ uniformly. Hence
\begin{equation}\label{eq:push}
X^1_*\nu\text{ is the area measure of }\partial N^1 .
\end{equation}

\begin{lemma}\label{lem:marks}
Let $x_0\in S$ be a point of the support of $\nu$, and let $X_{\mathrm e}$ be the map at the end of the path. For every $\eps>0$ there is $\tau_2>0$ such that for $\tau_0\le\tau_2$ and all sufficiently large $j$, depending on $\tau_0$, the distance of $X_{\mathrm e}(x_0)$ and $X^1(x_0)$ is smaller than $\eps$.
\end{lemma}
\begin{proof}
The maps $X_t\colon S\to M$ are equicontinuous for $d$, uniformly in $t$, $\tau_0$ and $j\ge j_0(\tau_0)$: the point $X_t(x)$ is the vector that is orthogonal to the dual surface $\ps N_t$ at $\Xh_t(x)$, by Lemma~\ref{lem:class}(b),(c) it depends uniformly continuously on this point, and the distance functions of the metrics $h_t$ are uniformly close to that of $(1+\tau)d$ with $0\le\tau\le1$. Let $Q\subset S$ be a small disc around $x_0$ with $\nu(\partial Q)=0$. Then $\nu(Q)>0$, and the oscillation of $X_t$ on $Q$ is at most a number $o_Q$, which does not depend on $t$, $\tau_0$ and $j\ge j_0(\tau_0)$ and tends to zero if $Q$ shrinks to $x_0$. In the following $Q$ is fixed, then $\tau_0$ is chosen small, and then $j$ large.

\emph{The areas along the path.} Let $da_t$ be the area element of $\partial N_t$, pulled back to $S$ by $X_t$. By~\eqref{eq:Hda} $da_t=da_t^*-K_{h_t}da_t^*$, where $da_t^*$ is the area element of $h_t$ and $K_{h_t}da^*_t$ its curvature form. On the first leg the curvature form does not depend on $t$, and $da_t=da_{1,j}+\tau\,da^*_{1,j}$, where $da^*_{1,j}$ is the area element of $h^{1,j}$. So $da_t(Q)$ increases by at most $C\tau_0$. The third leg is similar. On the second leg the curvature form is linear in $t$, and $da_t^*$ is constant up to a term that tends to zero for $j\to\infty$ and fixed $\tau_0$. The total variation on $Q$ of the change of the curvature form is at most the sum of the areas of $Q$ for the two ends of the leg, up to a term that tends to zero, because the difference of the forms $da^*$ at the two ends tends to zero. Since the areas of $Q$ for $h^{1,j}$ and for $\psi_j^*h^{2,j}$ in the sense of $da_{i,j}$ converge to $\nu(Q)$, we get for small $\tau_0$ and then large $j$
\begin{equation}\label{eq:areas}
da_t(Q)\ge\tfrac12\nu(Q),\qquad\int\Bigl|\frac{\partial}{\partial t}da_t\Bigr|(Q)\,dt\le4\nu(Q),
\end{equation}
where the integral, which need not be small, is taken over the whole path and $|\cdot|$ is the total variation.

\emph{Mean values.} We lift $Q$ to the universal cover and use a chart of $M$ around $X^1(x_0)$, in which the points $X_t(x)$ are vectors of $\R^3$. As long as $X_t(Q)$ is contained in the chart, let $y(t)$ be the mean value of $X_t$ on $Q$ with respect to $da_t$. The derivative of $da_t$ contributes to the derivative of $y$ only through the deviation of $X_t$ from $y(t)$. Hence
\[
|\dot y(t)|\le\frac C{da_t(Q)}\Bigl(\int_Q|\dot X_t|\,da_t+o_Q\Bigl|\frac{\partial}{\partial t}da_t\Bigr|(Q)\Bigr) .
\]
By~\eqref{eq:areas} and~\eqref{eq:total}
\[
\sup_Q|X_t-X_{t'}|\le2Co_Q+\frac{C\tau_0^{1/4}}{\nu(Q)}+Co_Q
\]
for all $t,t'$, where $C$ is another constant. If $Q$ is small, then $\tau_0$ small and then $j$ large, the right side is smaller than $\eps/2$ and than the size of the chart, so that $X_t(Q)$ does not leave the chart. Since $X^{1,j}\to X^1$ uniformly, the lemma follows.
\end{proof}

\subsection{Conclusion}
\begin{proof}[End of the proof of Theorem~\ref{thm:marked}]
By~\eqref{eq:end} the end of the path is $(g_2,a\circ X^{2,j}\circ\psi_j)$ with an isometry $a$ of the hyperbolic manifold that induces the identity of $\CC$; it depends on $\tau_0$ and $j$. In particular $X_{\mathrm e}=a\circ X^{2,j}\circ\psi_j$. By Section~\ref{sec:exit} $|g_2-g_1|<\delta'$ for every $\delta'>0$, and therefore $g_2=g_1$. Let $x_1,x_2,\dots$ be a dense sequence in the support of $\nu$. For every integer $m\ge1/\delta$ we choose first $\tau_0=\tau_0(m)\le1/m$ and then $j=j(m)\ge m$ such that the following holds for the path that belongs to $\tau_0$ and $j$: it is contained in $\U_{1/m}$, and the distance of $X_{\mathrm e}(x_i)$ and $X^1(x_i)$ is smaller than $1/m$ for $i=1,\dots,m$. This is possible by Section~\ref{sec:exit} with $\delta'=1/m$ and by Lemma~\ref{lem:marks}, applied to the finitely many points $x_1,\dots,x_m$ with $\eps=1/m$: we take $\tau_0(m)$ smaller than the finitely many bounds for $\tau_0$, and then $j(m)$ larger than the finitely many bounds for $j$. In the following $m\to\infty$, and all objects depend on $m$. The isometries $a$ map the domain $N^{2,j}$ to the last domain of the path, and both domains stay in a compact set. For a subsequence they converge to an isometry $a_*$ of $(M,\m_{g_1})$ that induces the identity of $\CC$. By Section~\ref{sec:exit} $a_*(N^2)=N^1$. The maps $X^{2,j}\circ\psi_j$ converge uniformly to $X^2$, since $X^{2,j}$ does and $\psi_j\to\id$. So the maps $X_{\mathrm e}=a\circ X^{2,j}\circ\psi_j$ converge uniformly to $a_*\circ X^2$ for the subsequence. By the choice of $\tau_0(m)$ and $j(m)$ they converge to $X^1$ at every point $x_i$. Hence $a_*\circ X^2=X^1$ at all points $x_i$, and since both maps are continuous,
\begin{equation}\label{eq:onsupp}
a_*\circ X^2=X^1\quad\text{on the support of }\nu .
\end{equation}

Let $\phi=(\Xh^1)^{-1}\circ a_*\circ\Xh^2$. This homeomorphism of $S$ is an isometry of $(S,d)$, since $\Xh^1$ and $\Xh^2$ are isometries and $a_*$ acts as an isometry from $\ps N^2$ to $\ps N^1$. It maps each component of $S$ to itself and is isotopic to the identity, because $\Xh^1$, $\Xh^2$ and $a_*$ are compatible with the markings. By~\eqref{eq:onsupp} $X^1\circ\phi=X^1$ on the support of $\nu$, that is, $\pi(\Xh^1(\phi(x)))=\pi(\Xh^1(x))$. The boundary $\partial N^1$ has at almost all of its points only one support plane, because Lipschitz functions are differentiable almost everywhere. By~\eqref{eq:push} $\pi^{-1}(\pi(\Xh^1(x)))$ consists of one point for $\nu$-almost all $x$. Hence $\phi(x)=x$ for $\nu$-almost all $x\in S$.

Let $S_l$ be a component of $S$. By~\eqref{eq:push} $\nu(S_l)$ is the area of the corresponding component of $\partial N^1$ and is positive, and $\nu\le(1+L)da_d$. So $\phi$ is the identity on a subset of $S_l$ of positive area. By Lemma~\ref{lem:unif} $(S,d)$ is isometric to $S$ with the metric $e^{2u}\sg$, where $u$ is of class $C^1$ and has bounded curvature. By the theorem of Huber and Reshetnyak, see~\cite[Thm.~7.6]{Tro22}, an isometry of such a metric is conformal or anticonformal with respect to $\sg$, and $\phi$ is conformal because it is isotopic to the identity. A conformal map of $S_l$ that is the identity on a set with an accumulation point is the identity. Therefore $\phi=\id$ and $a_*\circ\Xh^2=\Xh^1$. The dually marked domains are equivalent.
\end{proof}

With the proof in Section~\ref{sec:markings} this completes the proof of Theorem~\ref{thm:main}, with constants that depend on $N^1$ and are not uniform if $N^1$ becomes thin; the domain $N^2$ enters by its dual metric, its approximations and the uniqueness for smooth metrics.
\space
\section{Examples}\label{sec:examples}

The following domains do not belong to $\V(c)$ for any $c>0$.

\emph{Flat faces.} Let $N$ be one half of a ball, cut off by a plane through its centre. The points in the interior of the flat disc all have the same exterior unit normal vector, regarded as a point of $\dS$. So $\mu_K$ vanishes on a set of positive area. In the dual metric the disc becomes a point, at which the total angle is larger than $2\pi$, and the curvature is not bounded from below.

\emph{Polyhedra.} For a compact convex polyhedron with interior points the measure $\mu_K$ is a sum of atoms at the vertices, and the area is carried by the faces.

\emph{Ruled pieces.} Let $N$ be the convex hull of two disjoint balls of the same radius. An open part of its boundary consists of segments along which the normal vector is constant. The set of the normal vectors at the points of this part is a curve, and $\mu_K$ vanishes there.

\emph{Straight edges.} By Lemma~\ref{lem:class}(a) no segment is contained in the boundary of $\Nt$ if $N\in\V(c)$. For example, if one cuts the half-ball above once more by a plane through its centre that is orthogonal to the first one, one obtains a domain whose boundary contains a segment in which two flat faces meet.

\emph{Convex cores.} Let $M$ be a convex co-compact manifold whose convex core has interior points. The boundary of the core is a pleated surface. Outside the bending lamination, which has area zero, it is totally geodesic, and $\mu_K$ vanishes there. The set of the exterior normal vectors is not a surface but has dimension one, and rotations of the support plane do not define a metric on a surface homeomorphic to the boundary. For convex cores the bending lamination takes the place of the dual metric.

\emph{Convex sets without interior points.} A disc in a plane, a segment, and the convex core of a Fuchsian group are not compact hyperbolic manifolds with convex boundary in the sense of Section~\ref{sec:theorem}. The unit normal vectors of a segment of $\HH^3$ at its interior points form a great circle of $\dS$ of length $2\pi$. In Section~\ref{sec:proper} such limits are excluded by the condition on the lengths of closed geodesics.

The places where~\eqref{eq:class} enters the proof were listed in Section~\ref{sec:idea}; they are Lemma~\ref{lem:class}, Proposition~\ref{prop:approx}, Lemma~\ref{lem:unif}, Proposition~\ref{prop:LlogL} and Lemma~\ref{lem:speed}. The condition does not have the same role as a lower bound for the curvature in~\cite{TomZ}: there flat faces can be removed by scaling the metric, but if the curvature of the dual metric is not bounded from below, this is not changed by the multiplication with a constant.
\space
\appendix
\section{Auxiliary results}\label{sec:app}

We collect facts that are used in the text. For most of them we give short proofs in the form in which they are needed; for the others we quote the literature.

\subsection{The Monge--Amp\`ere equation in the plane}
For a convex function $u$ on a convex domain $U\subset\R^2$ let $\MA(u)$ be its Monge--Amp\`ere measure. If $\MA(u)=f\,dx$, we also write $\det D^2u=f$.

\begin{lemma}\label{lem:strict}
Let $u$ be a convex function on a convex domain in $\R^2$ with $\MA(u)\ge c\,dx$ for a constant $c>0$. Then $u$ is strictly convex.
\end{lemma}
This is due to Aleksandrov~\cite{Ale42}, see~\cite[Lemma~2.3 and Remark~2.4]{Moo15}. In higher dimensions it is false.
\begin{proof}
Suppose that $u$ is affine on a segment. After an affine change of coordinates and the subtraction of an affine function $u=0$ on $[-a,a]\times\{0\}$. An affine function that supports $u$ at an interior point of the segment is equal to $u$ on the whole segment. So the subdifferentials at all interior points are equal, and they are of the form $\{0\}\times[b_0,b_1]$. Let $v=u-b_1x_2$. For $x_2\ge0$ we have $v\ge0=v(x_1,0)$, and the derivative of $v$ at $(x_1,0)$ in the direction $(0,1)$ is zero. The quotients $v(x_1,r)/r$ decrease to zero for $r\to0$, and by the theorem of Dini uniformly for $|x_1|\le\frac34a$. Hence $v(x_1,r)\le\eps(\rho)r$ for these $x_1$ and $0<r\le\rho$, with $\eps(\rho)\to0$ for $\rho\to0$. Let $Q=[-\frac a2,\frac a2]\times(0,\frac\rho2)$. If $p=(p_1,p_2)$ is a subgradient of $v$ at a point of $Q$, then by convexity $|p_1|\le4\eps(\rho)\rho/a$ and $0\le p_2\le2\eps(\rho)$. Therefore $\frac12ca\rho\le\MA(v)(Q)\le16\eps(\rho)^2\rho/a$, which is false for small $\rho$.
\end{proof}

\begin{lemma}\label{lem:amp}
Let $\Sigma\subset\R^2$ be a bounded open convex set and $v$ a convex function, continuous on $\overline\Sigma$, with $v=0$ on $\partial\Sigma$. Then $|\min v|^2\le|\Sigma|\,\MA(v)(\Sigma)$.
\end{lemma}
This is the maximum principle of Aleksandrov, see~\cite[Lemma~2.5]{Moo15}.
\begin{proof}
Let $v(x_0)=\min v=-b$ with $b>0$. The union of the subdifferentials of $v$ contains the subdifferential at $x_0$ of the function whose graph is the cone over $\partial\Sigma$ with the vertex $(x_0,-b)$. This set is $b$ times the polar set of $\Sigma-x_0$. The set $\Sigma$ is contained in a parallelogram of area at most $2|\Sigma|$, for instance in a rectangle with one side parallel to a diameter of $\Sigma$. So $\Sigma-x_0$ is contained in a parallelogram with centre $0$ of area at most $8|\Sigma|$. The product of the areas of a parallelogram with centre $0$ and its polar set is $8$. Hence $\MA(v)(\Sigma)\ge b^2/|\Sigma|$.
\end{proof}

\begin{lemma}\label{lem:dirichlet}
Let $U\subset\R^2$ be a disc and $\zeta$ a continuous function on $\partial U$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every bounded measurable function $f\ge0$ on $U$ there is exactly one convex function $w$, continuous on $\overline U$, with $\det D^2w=f$ in $U$ and $w=\zeta$ on $\partial U$. If $\MA(w_1)\le\MA(w_2)$ in $U$ and $w_1\ge w_2$ on $\partial U$ for two convex functions that are continuous on $\overline U$, then $w_1\ge w_2$ in $U$.
\item If $w_1,w_2$ are the solutions for $f_1,f_2$ and the same boundary values, then
\[
\max|w_1-w_2|^2\le|U|\int_U|f_1-f_2|\,dx .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) See~\cite[Thms.~2.1 and~4.2]{Har06}; the results are due to Aleksandrov and to Rauch and Taylor~\cite{RT77}.

(b) Let $\det D^2z=|f_1-f_2|$ in $U$ and $z=0$ on $\partial U$. From the inequality $\det(P+Q)\ge\det P+\det Q$ for positive semidefinite symmetric matrices one gets by mollification $\MA(w_2+z)\ge\MA(w_2)+\MA(z)\ge\MA(w_1)$. By (a) $w_2+z\le w_1$, and by symmetry $|w_1-w_2|\le|z|$. We apply Lemma~\ref{lem:amp} to $z$.
\end{proof}

\begin{lemma}\label{lem:viscosity}
Let $v$ be a convex function of class $C^{1,1}$ on a domain in $\R^2$ and $G$ a continuous function.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that $\det D^2v\le G(x,v,Dv)$ almost everywhere. If a function $\zeta$ of class $C^2$ with $D^2\zeta>0$ touches $v$ from below at $x_0$, then $\det D^2\zeta(x_0)\le G(x_0,v,Dv)$.
\item Suppose that $\det D^2v\ge G(x,v,Dv)$ almost everywhere. If a function $\zeta$ of class $C^2$ touches $v$ from above at $x_0$, then $\det D^2\zeta(x_0)\ge G(x_0,v,Dv)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We replace $\zeta$ by $\zeta-\eps|x-x_0|^2$ with a small $\eps>0$. Then $v-\zeta$ has a strict local minimum at $x_0$. For all sufficiently small $p\in\R^2$ the function $v-\zeta-\langle p,x\rangle$ has a local minimum near $x_0$. So the Lipschitz map $D(v-\zeta)$ maps the set of these minima onto a neighbourhood of $0$, and this set has positive measure. At almost all of its points $v$ is twice differentiable, the inequality for $v$ holds, and $D^2v\ge D^2\zeta>0$. Hence $\det D^2\zeta\le\det D^2v\le G(x,v,Dv)$ at points arbitrarily close to $x_0$. We let these points tend to $x_0$ and then $\eps\to0$. The proof of (b) is the same with $\zeta+\eps|x-x_0|^2$ and local maxima; there $D^2\zeta\ge D^2v\ge0$.
\end{proof}
In Section~\ref{sec:approx} part~(a) is applied with the function $c_+G_1$ and part~(b) with $kG_1$.

\subsection{Traces}
\begin{lemma}\label{lem:adams}
Let $m$ be a finite measure on a closed smooth surface $S_0$ with $m(B_r)\le C_1r^{1+\delta}$ for all balls of radius $r\le1$, where $\delta>0$. Then $\int f^2dm\le C\|f\|_{1/2}^2$ for all smooth functions $f$, with a constant that depends only on $S_0$, $\delta$ and $C_1$.
\end{lemma}
This is a special case of a theorem of Adams~\cite[Thm.~1]{Ada71}.
\begin{proof}
With a partition of unity we may assume that $f$ is a function on $\R^2$ with support in a fixed disc. It is of the form $f(x)=\int k(x-z)g(z)\,dz$ with $\|g\|_{L^2}\le C\|f\|_{1/2}$, where $k$ is the Bessel kernel of order $\frac12$ and satisfies $0\le k(x)\le C|x|^{-3/2}$ and $\int k(x-y)k(z-y)\,dy\le C|x-z|^{-1}$. For $b\in L^2(m)$ and $g_b(z)=\int k(x-z)b(x)\,dm(x)$ therefore
\[
\|g_b\|_{L^2}^2\le C\iint\frac{|b(x)||b(z)|}{|x-z|}\,dm(x)\,dm(z)\le C\sup_x\int\frac{dm(z)}{|x-z|}\,\int b^2dm
\]
by the inequality $2|b(x)b(z)|\le b(x)^2+b(z)^2$. The supremum is finite because of $m(B_r)\le C_1r^{1+\delta}$. Since $\int fb\,dm=\int g\,g_b\,dz$, the assertion follows by duality.
\end{proof}

\subsection{Curvature measures}
For a closed convex set $\Omega\subset\HH^3$, $\Omega\neq\HH^3$, and a point $z\notin\Omega$ let $\pi_\Omega(z)\in\Omega$ be the nearest point, $\varrho(z)$ the distance, and $n_\Omega(z)$ the unit vector at $\pi_\Omega(z)$ in the direction of $z$. The pairs $(\pi_\Omega(z),n_\Omega(z))$ form the unit normal bundle of $\Omega$. For smooth boundary the equidistant surface at the distance $r$ has the area element $\det(\cosh r+\sinh r\,B)\,da$, and hence for every continuous function $\psi$ with compact support on the unit tangent bundle of $\HH^3$ and $R>0$
\begin{equation}\label{eq:steiner}
\int_{\{0<\varrho\le R\}}\psi(\pi_\Omega,n_\Omega)\,dv=\int_0^R\Bigl(\cosh^2r\int\psi\,da+\sinh r\cosh r\int\psi H\,da+\sinh^2r\int\psi K_e\,da\Bigr)dr ,
\end{equation}
where $\psi$ is evaluated at $(x,\nn(x))$ for $x\in\partial\Omega$.

\begin{lemma}\label{lem:measures}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let closed convex sets $\Omega_n\subset\HH^3$ converge to a closed convex set $\Omega\ne\HH^3$ with interior points, in the Hausdorff sense on compact sets. Then the area measures and the measures $\mu_K$ of $\partial\Omega_n$ converge weakly to those of $\partial\Omega$.
\item Let closed convex sets $\Omega_n$ with smooth boundary converge in this sense to a complete geodesic, a ray or a segment, and let $W_n$ be the part of $\partial\Omega_n$ between the planes that are orthogonal to the limit at two points of its relative interior, whose distance is $\delta_0$. Then $\int_{W_n}H\,da\to2\pi\delta_0$.
\item Let $N$ be a compact convex domain with interior points in a hyperbolic manifold. There are finite measures $\Theta_0,\Theta_1,\Theta_2$ on $\pN$ such that for $0<r<1$ and $t=\tanh r$ the area and the measure $\mu_K$ of $\partial N_r$ are the images under $\pi_r$ of $\cosh^2r(\Theta_0+t\Theta_1+t^2\Theta_2)$ and $\cosh^2r(t^2\Theta_0+t\Theta_1+\Theta_2)$. The image of $\Theta_0$ under $\pi$ is the area of $\partial N$, and $\Theta_0$ vanishes on the set of the pairs $(x,n)$ for which $x$ has more than one support plane. The image of $\Theta_2$ under $\pi$ is $\mu_K$.
\end{enumerate}
\end{lemma}
The statements (a) and the first formula in (c) are contained in results of Kohlmann~\cite{Kohlmann91}, see~\cite[Thms.~1 and~3]{Veronelli19}.
\begin{proof}
\emph{Step 1. Convergence of three measures.} Let $\Omega_n\to\Omega$ be any closed convex sets, where $\Omega$ need not have interior points. Outside the boundary of $\Omega$, which has measure zero, the functions $\varrho$, $\pi$ and $n$ for $\Omega_n$ converge to those for $\Omega$, and the volumes of $\Omega_n$ converge locally to that of $\Omega$. By dominated convergence the left side of~\eqref{eq:steiner} for $\Omega_n$ converges to that for $\Omega$, for all $\psi$ and $R$. The integrals of $\cosh^2r$, $\sinh r\cosh r$ and $\sinh^2r$ over $[0,R]$ are linearly independent functions of $R$. If the sets $\Omega_n$ have smooth boundary, it follows that the three integrals over $\partial\Omega_n$ on the right side of~\eqref{eq:steiner} converge, and that their limits $\Theta_0(\psi)$, $\Theta_1(\psi)$, $\Theta_2(\psi)$ depend only on $\Omega$. They define measures on the unit normal bundle of $\Omega$. Every closed convex set is locally a limit of convex sets with smooth strictly convex boundary, since this is true for compact convex sets. Hence $\Theta_0,\Theta_1,\Theta_2$ are defined for every $\Omega$, they satisfy the formula that corresponds to~\eqref{eq:steiner}, and they depend continuously on $\Omega$.

\emph{Step 2. The line.} For a geodesic $\ell$ the volume of the set of the points with $0<\varrho\le R$ over a piece of length $\delta_0$ is $2\pi\delta_0\int_0^R\sinh r\cosh r\,dr$. So $\Theta_0=\Theta_2=0$, and $\Theta_1$ has the mass $2\pi\delta_0$ over the piece. The same is true over the relative interior of a segment or a ray. For large $n$ the set $W_n$ is contained in a small neighbourhood of the piece: the part of $\Omega_n$ between the two planes is convex and contains points close to the piece, and if it contained a point at a distance larger than $\eps$ from the piece, it would also contain points at the distance $\eps$, in contradiction to the convergence on compact sets. It is therefore sufficient to use functions with compact support. The planes that bound the piece have measure zero for $\Theta_1$, and (b) follows.

\emph{Step 3. The measures $\Theta_0$ and $\Theta_2$.} Let $\Omega$ have interior points, let $\Omega_n\to\Omega$ have smooth strictly convex boundary, and let $u_n\to u$ be the corresponding convex functions in a projective chart. We consider functions $\psi$ whose support is contained in the preimage of a compact part of the chart. The gradients $Du_n$ are bounded there and converge to $Du$ almost everywhere, and the area elements and the normal vectors are continuous functions of $(x,u_n,Du_n)$. Therefore $\Theta_0(\psi)$ is the integral of $\psi(x,\nn(x))$ with respect to the area of $\partial\Omega$, where $\nn(x)$ is defined almost everywhere. For $\Omega_n$ we have $\int\psi K_e\,da=\int\psi(x_n(p),p)\,G(x_n(p),p)\,dp$ with the function $G$ of~\eqref{eq:muK}, where $x_n(p)$ is the boundary point at which $p$ is the gradient of $u_n$; its coordinate is the gradient at $p$ of the Legendre transform of $u_n$ on a slightly larger disc. These Legendre transforms converge uniformly on bounded sets, so that $x_n(p)\to x(p)$ for almost all $p$. The integrals converge to $\int\psi(x(p),p)\,G(x(p),p)\,dp$. By~\eqref{eq:muK} the image of $\Theta_2$ under $\pi$ is $\mu_K$. Together with Step~1 this proves (a) and the statements on $\Theta_0$ and $\Theta_2$ in (c).

\emph{Step 4. Parallel domains.} The first formula in (c) follows if we differentiate the formula that corresponds to~\eqref{eq:steiner} with respect to $R$. For smooth strictly convex domains the shape operator of $\partial N_r$ is $(\sinh r+\cosh r\,B)(\cosh r+\sinh r\,B)^{-1}$, and $\mu_K$ of $\partial N_r$ corresponds to $\det(\sinh r+\cosh r\,B)\,da=\cosh^2r\,(t^2+tH+K_e)\,da$. For general $N$ we approximate the universal cover locally by convex sets with smooth strictly convex boundary. The right side converges by Step~1, and the left side by (a), applied to the parallel domains.
\end{proof}

\subsection{Surfaces of bounded curvature}
\begin{lemma}\label{lem:klingenberg}
Let $h$ be a smooth metric on a closed surface with curvature at most $1$. The injectivity radius of $h$ is at least the minimum of $\pi$ and one half of the length of a shortest closed geodesic.
\end{lemma}
\begin{proof}
This is a theorem of Klingenberg. Let $x,x'$ be points whose distance is the injectivity radius $\rho$ and which are joined by a geodesic of this length that does not minimize the distance beyond $x'$. If they are conjugate along a shortest geodesic, then $\rho\ge\pi$. Otherwise each of them is a nearest cut point of the other, and they are joined by exactly two shortest geodesics, which form a geodesic loop that is smooth at both points; see~\cite[Lemma~3.1]{Xu17} for loops. So there is a closed geodesic of length $2\rho$.
\end{proof}

A complete length space is a $\mathrm{CAT}(\kappa)$ space, $\kappa>0$, if triangles of perimeter less than $2\pi\kappa^{-1/2}$ are not thicker than those in the sphere of curvature $\kappa$.

\begin{lemma}\label{lem:cat}
Let $S'$ be a closed surface, $\widetilde S'$ its universal cover and $\kappa>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $h$ be a smooth metric on $S'$ with curvature at most $\kappa$ whose null-homotopic closed geodesics have length at least $2\pi\kappa^{-1/2}$. Then $\widetilde S'$ with the lift of $h$ is a $\mathrm{CAT}(\kappa)$ space.
\item Let $d_j$ be the distance functions of metrics as in \textup{(a)}, and suppose that they converge uniformly to a metric $d$ on $S'$ that induces the topology. Then $\widetilde S'$ with the lift of $d$ is a $\mathrm{CAT}(\kappa)$ space. In a $\mathrm{CAT}(\kappa)$ space every closed local geodesic has length at least $2\pi\kappa^{-1/2}$.
\item Let $\gamma$ be a closed curve of length less than $2\pi\kappa^{-1/2}$ in a $\mathrm{CAT}(\kappa)$ space. There are a convex region in the sphere of curvature $\kappa$, bounded by a closed curve of the same length, and a $1$-Lipschitz map from this region to the space whose restriction to the boundary is a parametrization of $\gamma$ that preserves the arc length.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) goes back to Gromov, see~\cite[Prop.~II.4.16]{BH99}: a simply connected proper space with a cocompact group of isometries and curvature at most $\kappa$ that is not a $\mathrm{CAT}(\kappa)$ space contains a closed geodesic that is shorter than $2\pi\kappa^{-1/2}$. For the limits in (b) see~\cite[9.7]{AKP24}. A closed local geodesic that is shorter than $2\pi\kappa^{-1/2}$ consists of two arcs of equal length less than $\pi\kappa^{-1/2}$. Both are shortest curves~\cite[9.22]{AKP24}, and shortest curves of this length are unique~\cite[9.8]{AKP24}, a contradiction. The majorization theorem (c) is due to Reshetnyak, see~\cite[9.56]{AKP24}.
\end{proof}
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}